\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\usepackage[letterpaper,left=1.08in,right=1.08in,top=1in,bottom=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,backgrounds,fit}
\tikzset{every picture/.append style={line width=0.5pt}}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.1\baselineskip plus .3\baselineskip minus .2\baselineskip}%
  {.35\baselineskip}{\normalfont\bfseries}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {.8\baselineskip plus .2\baselineskip minus .15\baselineskip}%
  {.2\baselineskip}{\normalfont\itshape}}
\makeatother
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\theoremstyle{definition}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\HW}{\operatorname{HW}}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathcal K}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Sch}{\mathbb S}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\mult}[2]{[#1:#2]}
\newcommand{\Wedge}{\bigwedge\nolimits}
\newcommand{\sgn}{\operatorname{sgn}}
\title[All Kronecker coefficients are cubic plethysm coefficients]{All Kronecker Coefficients Are Cubic Plethysm Coefficients}
\author{Verity Nwabuisi}
\email{veritynwabuisi@gmail.com}
\hypersetup{pdftitle={All Kronecker Coefficients Are Cubic Plethysm Coefficients},pdfauthor={Verity Nwabuisi}}
\date{December 2, 2026}
\begin{document}
\begin{abstract}
For each $m$, the entire Kronecker table of $S_m$ occurs in the Schur expansion of a single symmetric cubic plethysm. Degree three is sharp for symmetric outer powers; with a square outer label, degree two suffices. The same face constructions realize every Kronecker coefficient as a permutation-invariant dimension in an irreducible general linear representation. For each fixed $b\ge2$, they also realize the coefficients of $s_\mu[h_b]$ in stable restriction and stable plethysm with rectangular labels. By choosing extremal Schur faces compatibly with Cartan multiplication, we also realize positively graded slices of mixed-tensor invariant algebras in ordinary Kronecker and rectangular quadratic and cubic plethysm algebras. In particular, every rational Ehrhart algebra occurs as a Kronecker stretching algebra. Quantitative constructions disprove the polynomial-height bounds in the relaxed saturation, positivity and modular-index hypotheses for Kronecker coefficients and rectangular cubic plethysm. Further constructions retain a prescribed staircase argument and realize entire counting tables on individual stretching rays.
\end{abstract}
\maketitle

\section{Introduction}
Let $g(\alpha,\beta,\gamma)$ denote the Kronecker coefficient of three partitions of $m$, and let $a^\lambda_{\mu,\nu}=\ip{s_\lambda}{s_\mu[s_\nu]}$ denote a Schur plethysm coefficient. Finding positive combinatorial interpretations of these multiplicities is the subject of Problems 10 and 9 of Stanley \cite{Stanley}. Our first result places the entire Kronecker table of $S_m$ in a single Schur expansion, with inner degree three.

\begin{theorem}\label{thm:main}
For $\alpha,\beta,\gamma\vdash m\ge1$, pad $\alpha,\beta,\gamma'$ to length $m$ and put
\begin{align*}
 D_m&=\binom m3+3m\binom m2+m,\\
 (u,v,w)&=\left(3m^2-4m+1,\;3\binom m2,\;\binom m2\right),\\
 \Theta&=((u+\alpha_i)_{i=1}^m,(v+\beta_i)_{i=1}^m,(w+\gamma'_i)_{i=1}^m).
\end{align*}
Then $\Theta\vdash 3D_m$ and
\begin{equation}\label{eq:main}
 g(\alpha,\beta,\gamma)=\ip{s_{\Theta'}}{h_{D_m}[h_3]}=\ip{s_\Theta}{e_{D_m}[e_3]}.
\end{equation}
The map $(\alpha,\beta,\gamma)\mapsto(D_m,\Theta')$ is injective and computable in polynomial time in unary encoding. In the family $h_D[h_b]$, the smallest inner degree for such a realization is $b=3$.
\end{theorem}

A positive counting rule with polynomial-size, polynomial-time verifiable witnesses for $h_D[h_3]$ would therefore give one for all Kronecker coefficients (with unary partition encoding). Fischer and Ikenmeyer \cite[Theorems 3.1, 3.2 and 7.1]{FI}, extending the discrete-tomography methods of Ikenmeyer, Mulmuley and Walter \cite{IMW}, established hardness of cubic plethysm and exact identities for a special class of Kronecker coefficients. Theorem~\ref{thm:main} gives a uniform identity for arbitrary triples, independently of whether Kronecker computation belongs to $\#\mathsf P$. A related precedent is Ikenmeyer and Panova's realization of ordinary Kronecker coefficients as reduced ones \cite{IPreduced}.

The construction starts from $A\otimes B\otimes C\subseteq\Wedge^3(A\oplus B\oplus C)$. We give $A,B,C$ weights $3,1,0$, so the triple tensor is the unique sector of weight four. An exterior power fills all the higher sectors and leaves the required number of factors at weight four. The filled sectors contribute a determinant character; this gives the shifts in Theorem~\ref{thm:main}. The underlying face reduction is classical (see \cite{Ressayre,Stembridge,Manivel}); the choice of sectors is what makes it possible to recover arbitrary Schur labels.

The same cubic sector occurs in the symmetric algebra $\Sym^\bullet V$: ordering its degrees and multidegrees by a negative cocharacter lets us isolate that sector in an exterior power of the whole algebra. The Schur powers of $\Sym^\bullet V$ encode restriction from $\GL_N$ to permutation matrices. Theorems~\ref{thm:inv} and \ref{thm:stable} thus give two further realizations: all Kronecker coefficients occur as trivial restriction multiplicities, and fixed-inner-degree plethysm occurs in stable restriction and stable plethysm with a rectangular general linear label. For each fixed inner and outer degree, a single stable rectangle suffices for all symmetric-inner plethysm coefficients, with arbitrary outer Schur labels. In particular the trivial restriction problem and the two rectangular stable problems inherit the complexity of Kronecker coefficients.

A rectangle can also select a representation at the threshold by complementation. This accounts for the square-outer quadratic realization of Proposition~\ref{prop:squarequad}, and for a single tensor product containing the whole Kronecker table (Proposition~\ref{prop:fixed}). Fixing the sectors and varying the width of the rectangles then allows us to preserve Cartan multiplication. Write
\[
 \B(A,B,C)=\Sym(A\otimes B\otimes C)^{U_A\times U_B\times U_C},
\]
with its grading by triples of partitions. Its homogeneous dimensions are Kronecker coefficients. Section~\ref{sec:algebra} identifies graded slices of this algebra with slices of rectangular-outer quadratic and cubic plethysm algebras.

Which algebras occur as such slices? A rectangular Schur module on $Y\oplus Z$ has an affine chart with coordinates in $Y\otimes Z^*$. Using these charts, we construct mixed tensors from pairwise contractions within a single tensor grid. Theorem~\ref{mix:thm:main} realizes every positively graded highest-weight slice of a polynomial algebra on a sum of mixed tensors of general linear groups. Two target partition shapes are fixed up to scale, one square at the base scale; the realization preserves the grading and multiplication, including zero components.

Conversely to the usual search for polyhedral models of multiplicities, every rational Ehrhart algebra occurs here with its original grading. For these algebras the auxiliary spaces can all be lines, leading to the quantitative scalar construction in Section~\ref{sec:poly}. It yields superpolynomial saturation and positivity indices (Corollary~\ref{cor:gct}), universality with a staircase label, and a realization of an entire counting table on consecutive degrees of one stretching ray (Corollary~\ref{cor:singleray}). The paper concludes with three conjectures about the scope of these constructions.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,
  arr/.style={-{Stealth[length=1.7mm,width=1.4mm]},line width=0.5pt},
  lab/.style={font=\scriptsize,inner sep=1.5pt}]
\hypersetup{linkcolor=black}
\node (R)  at (0.2,3.95) {$R_\lambda$};
\node (N)  at (0.2,2.75) {$N_{\alpha,\beta,\gamma}$};
\node (F)  at (0.2,1.55) {$g(R_m,T_m,F_m)$};
\node (g)  at (5.6,2.75) {$g(\alpha,\beta,\gamma)$};
\node (I)  at (5.6,4.35) {$\dim(\Sch_\Lambda\C^N)^{S_N}$};
\node (st) at (11.6,5.55) {$\bar r^{\kappa}_{\tau}=\bar p(\tau,\kappa)$};
\node (c3) at (11.6,4.15) {$\ip{s_\rho}{h_D[h_3]}$};
\node (c2) at (11.6,2.75) {$\ip{s_\lambda}{s_\mu[h_2]}$};
\node (cq) at (11.6,1.35) {$\ip{s_\rho}{s_{(Q^Q)}[h_2]}$};
\node (K)  at (5.6,-1.0) {$\K_{\alpha,\beta,\gamma}\subset\B(A,B,C)$};
\node (M)  at (0.2,0.1) {$\Sym(M)^U$};
\node (P)  at (0.2,-1.0) {$\C[S_P]$};
\node (X)  at (0.2,-2.1) {$\C[X_1,\ldots,X_k]$};
\node (p3) at (11.6,-0.4) {$\mathcal P^{(3)}_{\kappa,\Lambda}$};
\node (p2) at (11.6,-1.6) {$\mathcal P^{(2)}_{\kappa,\Lambda}$};
\draw[arr] (R.east) -- node[lab,above,sloped]{\ref{thm:rows}} (g.north west);
\draw[arr] (N) -- node[lab,above]{\ref{thm:nl}} (g);
\draw[arr] (g.south west) -- node[lab,above,sloped]{\ref{prop:fixed}} (F.east);
\draw[arr] (g.north east) -- node[lab,above,sloped]{\ref{thm:main}} (c3.west);
\draw[arr] (g) -- node[lab,above]{\eqref{eq:rectquad}} (c2);
\draw[arr] (g) -- node[lab,right]{\ref{thm:inv}} (I);
\draw[arr] (c3) -- node[lab,right]{\ref{thm:stable}} (st);
\draw[arr] (c2) -- node[lab,right]{\ref{prop:quad}} (c3);
\draw[arr] (c2) -- node[lab,right]{\ref{prop:squarequad}} (cq);
\draw[arr] (M.east) -- node[lab,above,sloped]{\ref{mix:thm:main}} (K.north west);
\draw[arr] (P) -- node[lab,above]{\ref{thm:poly}} (K);
\draw[arr] (X.east) -- node[lab,below,sloped]{\ref{thm:stairweights}} (K.south west);
\draw[arr] (K.north east) -- node[lab,above,sloped]{\ref{thm:gradedcubic}} (p3.west);
\draw[arr] (K.south east) -- node[lab,below,sloped]{\ref{thm:gradedquad}} (p2.west);
\draw[arr,densely dashed] (K) -- node[lab,right]{$\dim$} (g);
\end{tikzpicture}
\caption{The main realizations, labelled by the results that prove them. Arrows in the upper half identify multiplicities; those in the lower half are isomorphisms of graded algebras, with graded slices on the left for $\Sym(M)^U$.}
\label{fig:roadmap}
\end{figure}

We work over $\C$. Complexity statements use unary partition encoding unless specified otherwise. The all-empty Kronecker instance has value $1$. Plethysm with an empty outer or inner partition is immediate, so we consider positive degrees.

\section{Extremal Schur faces}\label{sec:faces}
The cubic example requires two facts: a maximal weight space of a Schur functor separates into Schur functors of the weight sectors, and a highest-weight vector on this face for the block group is already highest for the whole group. We will also need the compatibility of this separation with products. We give all three statements together, so that subsequent constructions use the same convention for their faces.

Write $\Sch_\lambda V$ for the Schur module, $\lambda'$ for the conjugate partition, and $(k^r)$ for $r$ parts equal to $k$. We use the Hall inner product and the notation $\mult{U}{X}$ for multiplicity of an irreducible $U$ in $X$. All partitions in concatenations are padded to the indicated block lengths. We use Schur--Weyl duality and the Cauchy identities (see \cite[Chapter I]{Macdonald}) in the forms
\begin{align}
\Sch_\gamma(A\otimes B)&\cong\bigoplus_{\alpha,\beta}g(\alpha,\beta,\gamma)\Sch_\alpha A\otimes\Sch_\beta B,\label{eq:tensor}\\
\Wedge^m(A\otimes B\otimes C)&\cong\bigoplus_{\alpha,\beta,\gamma}g(\alpha,\beta,\gamma)\Sch_\alpha A\otimes\Sch_\beta B\otimes\Sch_{\gamma'}C,\label{eq:wedge}\\
\Sym^m(A\otimes B)&\cong\bigoplus_{\xi\vdash m}\Sch_\xi A\otimes\Sch_\xi B,\label{eq:cauchy}\\
\Wedge^m(A\otimes B)&\cong\bigoplus_{\xi\vdash m}\Sch_\xi A\otimes\Sch_{\xi'} B.\label{eq:dcauchy}
\end{align}
The sign twist $[\gamma']=[\gamma]\otimes\sgn$ gives \eqref{eq:wedge}. The symmetric-function involution $\omega(s_\lambda)=s_{\lambda'}$ satisfies
\begin{equation}\label{eq:omega}
\omega(s_\mu[s_\nu])=\begin{cases}s_\mu[s_{\nu'}],&|\nu|\text{ even},\\s_{\mu'}[s_{\nu'}],&|\nu|\text{ odd}.\end{cases}
\end{equation}
This follows by applying $\omega(p_j)=(-1)^{j-1}p_j$ to the power-sum expansion: on $p_r[s_\nu]$ the extra sign relative to $p_r[s_{\nu'}]$ is $(-1)^{(r-1)|\nu|}$.

Let $V=\bigoplus_i V_i$ with ordered bases, and let $L=\prod_i\GL(V_i)$. Choose a central cocharacter $\zeta$ acting on $V_i$ by $t^{c_i}$, with $c_1>\cdots>c_k$. For an $L$-module with weights bounded above write $X_{\max}$ for its top weight space.
\begin{lemma}[Face extraction]\label{lem:face}
(i) In a polynomial $\GL(V)$-module, the $L$-highest-weight vectors on a maximal $\zeta$-face are precisely the $\GL(V)$-highest-weight vectors there. The assertion holds on the weight space at any upper bound for the weights of the module, even if that space is zero.

(ii) Suppose $Y=\bigoplus_{j=1}^s Y_j$ is an $L$-module with strictly decreasing cocharacter weights on its weight spaces, of dimensions $d_j$. For a partition $\kappa$, with $\ell(\kappa)\le\dim Y$ when $Y$ is finite-dimensional, and with consecutive blocks $\kappa^{[j]}$ of lengths $d_j$,
\begin{equation}\label{eq:block}
 (\Sch_\kappa Y)_{\max}\cong\bigotimes_j\Sch_{\kappa^{[j]}}Y_j.
\end{equation}
In particular, if $Y=Y_>\oplus Y_0\oplus Y_<$ is split at a threshold, $H=\dim Y_>$ and $k\ge\mu_1$, $\ell(\mu)\le\dim Y_0$, then
\begin{equation}\label{eq:sat}
 (\Sch_{(k^H,\mu)}Y)_{\max}\cong(\det Y_>)^k\otimes\Sch_\mu Y_0.
\end{equation}
(iii) The identifications in \eqref{eq:block}, over all polynomial Schur labels $\kappa$, may be chosen compatibly with Cartan multiplication. Under these identifications, the product of top faces is the blockwise Cartan product.
\end{lemma}
\begin{proof}
Raising operators between distinct $V_i$ have positive cocharacter weight and annihilate the top face, proving (i). For (ii), regard $\Sch_\kappa Y$ as an irreducible $\GL(Y)$-module. By the Poincar\'e--Birkhoff--Witt theorem its top face is generated from its highest-weight line by lowering operators of weight zero, namely those within the $Y_j$. This is the irreducible module for $\prod_j\GL(Y_j)$ with highest weight given by the padded blocks of $\kappa$. Restriction to $L$ proves \eqref{eq:block}; filling the first $H$ rows with $k$ proves \eqref{eq:sat}. If there are infinitely many weight spaces but only finitely many at or above any threshold, the same argument applies to a finite initial segment containing the blocks of $\kappa$; lower weights cannot contribute to the top face. For (iii), realize the polynomial Cartan algebra of $Y$ in the coordinate ring of a matrix space, taking highest-weight vectors on the second factor. Choose its highest-weight vectors in the fundamental Schur degrees, and use their products in every other degree. The product on the top faces is equivariant for $\prod_j\GL(Y_j)$, and on their highest-weight vectors it is nonzero and adds the Schur degrees. In the product of the block Cartan algebras choose highest-weight vectors in the fundamental degrees as well, and use their products. Normalize each face isomorphism by sending its chosen highest-weight vector to the corresponding product vector on the block side. These vectors multiply exactly in both algebras. The two equivariant maps from the tensor product of any two faces to the next face then agree on the tensor of highest-weight vectors; multiplicity one of the Cartan component implies that they agree everywhere. This assertion applies to finite-dimensional $Y$; for the infinite-dimensional use of (ii) only the finite initial segment is needed. Equivalently, the top faces form a multigraded subalgebra of the polynomial Cartan algebra, because the maximum cocharacter weight is linear in the Schur label.
\end{proof}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=0.34cm,y=0.34cm,font=\small]
\begin{scope}
\foreach \i/\len in {1/9,2/8,3/6,4/6,5/4,6/3,7/1}
  \foreach \c in {1,...,\len} \draw[black!40,line width=0.5pt] (\c-1,-\i) rectangle (\c,-\i+1);
\draw[line width=0.9pt] (0,0) -- (9,0) -- (9,-1) -- (8,-1) -- (8,-2) -- (6,-2) -- (6,-4) -- (4,-4) -- (4,-5) -- (3,-5) -- (3,-6) -- (1,-6) -- (1,-7) -- (0,-7) -- cycle;
\draw[line width=0.9pt] (0,-2) -- (6,-2) (0,-5) -- (3,-5);
\draw[densely dashed,line width=0.5pt] (8,-2) -- (14.4,-2) (4,-5) -- (14.4,-5);
\draw[decorate,decoration={brace,amplitude=3pt}] (-0.35,-2) -- (-0.35,0) node[midway,left=4pt]{$d_1$};
\draw[decorate,decoration={brace,amplitude=3pt}] (-0.35,-5) -- (-0.35,-2) node[midway,left=4pt]{$d_2$};
\draw[decorate,decoration={brace,amplitude=3pt}] (-0.35,-7) -- (-0.35,-5) node[midway,left=4pt]{$d_3$};
\node[right] at (10.4,-1) {$\Sch_{\kappa^{[1]}}Y_1$};
\node[right] at (10.4,-3.5) {$\Sch_{\kappa^{[2]}}Y_2$};
\node[right] at (10.4,-6) {$\Sch_{\kappa^{[3]}}Y_3$};
\end{scope}
\begin{scope}[xshift=7.9cm]
\fill[black!18] (0,0) rectangle (6,-3);
\foreach \i/\len in {1/6,2/6,3/6,4/4,5/2,6/1}
  \foreach \c in {1,...,\len} \draw[black!40,line width=0.5pt] (\c-1,-\i) rectangle (\c,-\i+1);
\draw[line width=0.9pt] (0,0) -- (6,0) -- (6,-3) -- (4,-3) -- (4,-4) -- (2,-4) -- (2,-5) -- (1,-5) -- (1,-6) -- (0,-6) -- cycle;
\draw[line width=0.9pt] (0,-3) -- (4,-3);
\draw[densely dashed,line width=0.5pt] (6,-3) -- (11.8,-3);
\draw[decorate,decoration={brace,amplitude=3pt}] (-0.35,-3) -- (-0.35,0) node[midway,left=4pt]{$H$};
\draw[decorate,decoration={brace,amplitude=3pt}] (0,0.35) -- (6,0.35) node[midway,above=4pt]{$k$};
\node[right] at (7.4,-1.5) {$(\det Y_>)^k$};
\node[right] at (7.4,-4.5) {$\Sch_\mu Y_0$};
\end{scope}
\end{tikzpicture}
\caption{Lemma~\ref{lem:face}(ii). Left: cutting $\kappa$ into consecutive blocks of $d_j=\dim Y_j$ rows gives the Schur factors of the top face. Right: a rectangle of $H=\dim Y_>$ rows contributes only a determinant, and leaves $\Sch_\mu$ at the threshold.}
\label{fig:face}
\end{figure}
Figure~\ref{fig:face} shows the two forms in which part (ii) is used. In \eqref{eq:block} we can prescribe the Schur factors on finitely many weight levels, up to determinant twists. Given dominant integral weights $\eta^{[j]}$ of $\GL(Y_j)$ (negative entries allowed), choose nonnegative integers $k_j$ from the last block upward so that $\eta^{[j]}+(k_j^{d_j})$ are nonnegative and their concatenation is dominant. Formula \eqref{eq:block} then realizes $\bigotimes_j\Sch_{\eta^{[j]}}Y_j$ (with rational Schur modules allowed), twisted by $\prod_j(\det Y_j)^{k_j}$. The same choice can be made with zero weights on all unused sectors. We use this observation in Section~\ref{sec:combine}.

For a dominant integral weight $\lambda=(\lambda_1,\ldots,\lambda_d)$, allowing negative entries, we use $\Sch_\lambda E$ for the corresponding rational Schur module and write $\lambda^\vee=(-\lambda_d,\ldots,-\lambda_1)$, so $\Sch_{\lambda^\vee}E\cong(\Sch_\lambda E)^*$. We use $\HW$ for a highest-weight space.

For $k=1,\mu=(1^m)$, saturation says $(\Wedge^{H+m}Y)_{\max}=\det(Y_>)\otimes\Wedge^mY_0$. Exterior powers thus turn an interior sector into a highest-weight face. Finally, determinants are evaluated using $\det(\Wedge^j E)=(\det E)^{\binom{d-1}{j-1}}$, $\det(\Sym^j E)=(\det E)^{\binom{d+j-1}{j-1}}$ for $d=\dim E$, and the usual tensor determinant rule. These identities follow by counting the total exponent of any basis vector.

\section{Cubic plethysm}\label{sec:cubic}
We first apply the face lemma with an exterior outer power. In this case every block of the outer label consists of ones or zeros, and saturating a weight sector simply means taking its determinant. The only sector that is not saturated will carry the multiplicity we seek.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $V=A\oplus B\oplus C$, all three blocks of dimension $m$, with cocharacter $(3,1,0)$. In $Y=\Wedge^3 V$ the multidegree $(i,j,k)$ has weight $3i+j$. The threshold $4$ singles out $Y_0=A\otimes B\otimes C$, with exactly four higher sectors:
\begin{equation*}
 Y_>=\Wedge^3 A\oplus(\Wedge^2 A\otimes B)\oplus(\Wedge^2 A\otimes C)\oplus(A\otimes\Wedge^2 B).
\end{equation*}
Their dimension is $D_m-m$. Figure~\ref{fig:sectors} shows the ten sectors and the threshold. To compute the determinant use $\det(\bigwedge^2 A)=(\det A)^{m-1}$, $\det(\bigwedge^3 A)=(\det A)^{\binom{m-1}{2}}$, and $\det(X\otimes Z)=(\det X)^{\dim Z}(\det Z)^{\dim X}$. For $m\ge2$ the resulting exponents are
\[
 u=\binom{m-1}{2}+2m(m-1)+\binom m2,\qquad
 v=3\binom m2,\qquad w=\binom m2.
\]
For $m=1$ all higher exterior sectors are zero and the shifts vanish, as in the theorem.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,x=1.78cm,y=1.42cm,
  lab/.style={fill=black!14,inner sep=1pt}]
\fill[black!14] (0,3) -- (-2.5,0.5) -- (1.6667,1.3333) -- cycle;
\draw[line width=0.6pt] (0,3) -- (-3,0) -- (3,0) -- cycle;
\draw[black!55,line width=0.5pt] (-1,2)--(1,2) (-2,1)--(2,1) (-2,1)--(-1,0)--(1,2) (2,1)--(1,0)--(-1,2);
\draw[densely dashed,line width=0.8pt] (-2.85,0.43) -- (2.45,1.49) node[right,font=\footnotesize]{$3i+j=4$};
\foreach \x/\y in {0/3,-1/2,1/2,-2/1} \fill (\x,\y) circle (2pt);
\draw[fill=white,line width=0.8pt] (0,1) circle (2.8pt);
\foreach \x/\y in {2/1,-3/0,-1/0,1/0,3/0} \draw[fill=white,line width=0.5pt] (\x,\y) circle (1.6pt);
\node[above=2pt] at (0,3) {$\Wedge^3A$\;\footnotesize$(9)$};
\node[left=4pt] at (-1,2) {$\Wedge^2A\otimes B$\;\footnotesize$(7)$};
\node[above right=-1pt and 2pt] at (1,2) {$\Wedge^2A\otimes C$\;\footnotesize$(6)$};
\node[left=4pt] at (-2,1) {$A\otimes\Wedge^2B$\;\footnotesize$(5)$};
\node[lab,above=6pt] at (0.02,1) {$A\otimes B\otimes C$\;\footnotesize$(4)$};
\node[right=5pt] at (2.03,0.97) {$A\otimes\Wedge^2C$\;\footnotesize$(3)$};
\node[below=3pt] at (-3,0) {$\Wedge^3B$\;\footnotesize$(3)$};
\node[below=3pt] at (-1,0) {$\Wedge^2B\otimes C$\;\footnotesize$(2)$};
\node[below=3pt] at (1,0) {$B\otimes\Wedge^2C$\;\footnotesize$(1)$};
\node[below=3pt] at (3,0) {$\Wedge^3C$\;\footnotesize$(0)$};
\end{tikzpicture}
\caption{The ten multidegrees of $\Wedge^3(A\oplus B\oplus C)$ with their weights $3i+j$. The level line of weight four meets only $A\otimes B\otimes C$; the four sectors above it are filled.}
\label{fig:sectors}
\end{figure}

By \eqref{eq:sat}, the top face of $\Wedge^{D_m}Y$ is
\[
 (\det A)^u(\det B)^v(\det C)^w\otimes\Wedge^m(A\otimes B\otimes C).
\]
Using \eqref{eq:wedge} gives the weight $\Theta$ with multiplicity $g(\alpha,\beta,\gamma)$. The gaps $u-v\ge m$ and $v-w\ge m$ for $m\ge2$ ensure dominance; for $m=1$, $\Theta=(1,1,1)$. Its size is $m(u+v+w)+3m=3D_m$, and its cocharacter weight is $3mu+mv+4m$, exactly the weight of the filled sectors and the $m$ threshold factors. Lemma~\ref{lem:face}(i) and \eqref{eq:omega} give \eqref{eq:main}. The three padded blocks recover the input, and $D_m=O(m^3)$. Finally, $h_D[h_1]=h_D$ and $h_D[h_2]=\sum_{\lambda\vdash D}s_{2\lambda}$ are multiplicity-free \cite{Macdonald}, whereas $g((4,2),(4,2),(3,2,1))=2$.
\end{proof}

For example, when $m=2$ the outer degree is $8$ and the shifts are $(5,3,1)$. The triple $((2),(2),(2))$ gives $\Theta=(7,5,5,3,2,2)$, hence $\ip{s_{(6,6,4,3,3,1,1)}}{h_8[h_3]}=1$. All other triples of partitions of two are realized in the same Schur expansion, including those with zero multiplicity. Figure~\ref{fig:theta} draws $\Theta$ for a triple of partitions of three.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=0.37cm,y=0.37cm,font=\small]
\newcommand{\rowbox}[3]{
  \foreach \c in {1,...,#2} \draw[black!35,line width=0.5pt] (\c-1,-#1) rectangle (\c,-#1+1);
  \ifnum#3>0 \foreach \c in {1,...,#3} \filldraw[fill=black!28,line width=0.5pt] ({#2+\c-1},-#1) rectangle ({#2+\c},-#1+1); \fi}
\rowbox{1}{16}{2}\rowbox{2}{16}{1}\rowbox{3}{16}{0}
\rowbox{4}{9}{2}\rowbox{5}{9}{1}\rowbox{6}{9}{0}
\rowbox{7}{3}{2}\rowbox{8}{3}{1}\rowbox{9}{3}{0}
\draw[line width=0.9pt] (0,0) -- (18,0) -- (18,-1) -- (17,-1) -- (17,-2) -- (16,-2) -- (16,-3) -- (11,-3) -- (11,-4) -- (10,-4) -- (10,-5) -- (9,-5) -- (9,-6) -- (5,-6) -- (5,-7) -- (4,-7) -- (4,-8) -- (3,-8) -- (3,-9) -- (0,-9) -- cycle;
\draw[line width=0.9pt] (0,-3) -- (11,-3) (0,-6) -- (5,-6) (16,0) -- (16,-2) (9,-3) -- (9,-5) (3,-6) -- (3,-8);
\draw[decorate,decoration={brace,amplitude=4pt}] (-0.35,-3) -- (-0.35,0) node[midway,left=5pt]{$A$};
\draw[decorate,decoration={brace,amplitude=4pt}] (-0.35,-6) -- (-0.35,-3) node[midway,left=5pt]{$B$};
\draw[decorate,decoration={brace,amplitude=4pt}] (-0.35,-9) -- (-0.35,-6) node[midway,left=5pt]{$C$};
\node[fill=white,inner sep=1.5pt] at (8,-1.5) {$u=16$};
\node[fill=white,inner sep=1.5pt] at (4.5,-4.5) {$v=9$};
\node[fill=white,inner sep=1pt] at (1.5,-7.5) {\footnotesize$w{=}3$};
\node[anchor=west] at (18.3,-0.8) {$\alpha$};
\node[anchor=west] at (11.3,-3.8) {$\beta$};
\node[anchor=west] at (5.3,-6.8) {$\gamma'$};
\end{tikzpicture}
\caption{The partition $\Theta=(18,17,16,11,10,9,5,4,3)$ of Theorem~\ref{thm:main} for $m=3$ and $\alpha=\beta=\gamma=(2,1)$. The white cells are the determinant shifts $u,v,w$; here $\ip{s_{\Theta'}}{h_{31}[h_3]}=g(\alpha,\beta,\gamma)=1$.}
\label{fig:theta}
\end{figure}

Replacing the exterior cube by the symmetric cube gives the other two cubic families. Unequal block dimensions can also reduce the size of the construction.
\begin{corollary}[Dual and adaptive realizations]\label{cor:dual}
Set $D_m^+=\binom{m+2}{3}+3m\binom{m+1}{2}+m$ and
\[
 (u^+,v^+,w^+)=\left(3m^2+4m+1,\;3\binom{m+1}{2},\;\binom{m+1}{2}\right).
\]
With $\Theta^+$ defined using these shifts in Theorem~\ref{thm:main},
\[
 g(\alpha,\beta,\gamma)=\ip{s_{\Theta^+}}{e_{D_m^+}[h_3]}=\ip{s_{(\Theta^+)'}}{h_{D_m^+}[e_3]}.
\]
If $\ell(\alpha),\ell(\beta),\ell(\gamma)\le L$ for $L\ge2$, there is also a realization in $h_D[h_3]$ with $D=\binom L3+2L\binom L2+(\binom L2+1)m$ and output Durfee rank at most $\max(2L,\binom{L+1}{2})$. It realizes every simultaneous stretching value $g(t\alpha,t\beta,t\gamma)$: the outer degree is affine in $t$, and the output label is the same padded concatenation with $tm$ in place of $m$.
\end{corollary}
\begin{proof}
For the first assertion replace every inner exterior power in the preceding proof by the corresponding symmetric power, retaining the outer exterior power. The higher sectors have total dimension $D_m^+-m$. Using $\det(\Sym^j A)=(\det A)^{\binom{m+j-1}{j-1}}$ gives $u^+=\binom{m+2}{2}+2m(m+1)+\binom{m+1}{2}=3m^2+4m+1$ and the stated $v^+,w^+$. Both successive gaps are at least $m$, so the same dominant-weight argument applies. For the second assertion take block dimensions $(L,L,m)$. The shifts become $u=(L-1)(m+2L-1)$, $v=3w$, $w=\binom L2$, and the output is the conjugate of the same padded concatenation, now of lengths $(L,L,m)$. The gaps $u-v\ge m$ and $v-w\ge L$ ensure dominance since $\gamma'_1\le L$. All rows past the first $2L$ have length at most $w+L$, proving the Durfee bound. Replacing $m$ by $tm$ with $L$ fixed proves the assertion on stretching for $t>0$. At $t=0$ the same construction uses a zero-dimensional $C$ and fills all the higher sectors, giving a single determinant character and multiplicity one.
\end{proof}
For any outer Schur functor of degree $D$, take $\dim E$ sufficiently large. The maximal face of $\Wedge^{b+1}(\C\oplus E)$ for weights $(1,0)$ is $\C\otimes\Wedge^b E$. Applying Lemma~\ref{lem:face} to its Schur power prepends a row of length $D$ to the output partition of a coefficient of $s_\mu[e_b]$: its width is at most $D$ since each tensor factor is exterior. This is the row-prepending identity of de Boeck, Paget and Wildon \cite[Theorem 1.1]{dBPW}. Iteration and \eqref{eq:omega} give the same realizations in all four symmetric/exterior families at every fixed $b\ge3$.

In the cubic construction the unsaturated sector had three tensor factors. If two of the factors are drawn from the same block, we instead obtain $\Wedge^2 B\otimes A$. The auxiliary space $A$ can carry an outer Schur label through the exterior Cauchy identity. This gives a way to absorb the outer label of a quadratic plethysm into the output partition.
\begin{proposition}[Quadratic plethysm in cubic plethysm]\label{prop:quad}
For $\mu\vdash d\ge1$, $\lambda\vdash 2d$, set $N=2d+1$, $u=\binom{N-1}{2}$, $D=\binom N3+d$. Then
\[
 \ip{s_\lambda}{s_\mu[h_2]}=\ip{s_{((N+\mu_i)_{i=1}^u,\lambda)}}{h_D[h_3]}.
\]
The analogous formula for $s_\mu[e_2]$ replaces the final $\lambda$ by $\lambda'$.
\end{proposition}
\begin{proof}
For $V=B\oplus A$ of dimensions $N,\mu_1$ and weights $(1,0)$, the top two sectors of $\Wedge^3 V$ are $\Wedge^3 B$ and $\Wedge^2 B\otimes A$. Saturate the first and apply \eqref{eq:dcauchy} to the second. The resulting top face of $\Wedge^D(\Wedge^3 V)$ is
\[
 (\det B)^u\otimes\bigoplus_{\xi\vdash d}\Sch_\xi(\Wedge^2 B)\otimes\Sch_{\xi'}A.
\]
The dominant weight $((u+\tau_i)_{i=1}^N,\mu')$ has multiplicity $\ip{s_\tau}{s_\mu[e_2]}$. Its conjugate is $((N+\mu_i)_{i=1}^u,\tau')$, since $u\ge\ell(\mu)$. Apply \eqref{eq:omega}, with $\tau=\lambda'$ or $\lambda$, respectively.
\end{proof}

The same proof absorbs arbitrary outer labels for each fixed symmetric inner degree $b\ge2$ into a symmetric outer power with odd inner degree $B$, where $B=b+1$ for even $b$ and $B=b+2$ for odd $b$. Indeed, take $N=bd+1$ and saturate $\bigwedge^{b+1}\C^N$ inside $\bigwedge^{b+1}(\C^N\oplus E)$, leaving $d$ factors in $\bigwedge^b\C^N\otimes E$. Exterior Cauchy selects the outer Schur label; the determinant shift $\binom{N-1}{b}\ge d$ ensures dominance. When $b$ is odd, use the row-prepending identity once before applying $\omega$. The conjugations in \eqref{eq:omega} select the required input label in either parity. The outer degree $\binom{N}{b+1}+d$ depends only on $b,d$ and is polynomial in unary size for fixed $b$.

For inner degree two, Proposition~\ref{prop:quad} eliminates the outer Schur label entirely. For general inner degree we can still eliminate that label, at the expense of changing the inner representation.

\begin{proposition}[Outer absorption]\label{prop:absorb}
For $\mu\vdash d\ge1$, $\nu\vdash b\ge1$, $\lambda\vdash bd$, let $P\ge\max(\ell(\lambda),\ell(\nu))$. Pad $\lambda,\nu$ to length $P$ and set $\eta=(\nu+(1^P),1)$, $\Lambda=(\lambda+(d^P),\mu)$. Then
\[
 \ip{s_\lambda}{s_\mu[s_\nu]}=\ip{s_\Lambda}{h_d[s_\eta]}.
\]
\end{proposition}
\begin{proof}
On $A\oplus B$ with $\dim A=P$ and $\dim B\ge\ell(\mu)$, the top face of $\Sch_\eta(A\oplus B)$ for weights $(1,0)$ is $\det(A)\otimes\Sch_\nu A\otimes B$. Its $d$th symmetric power has top face $(\det A)^d\otimes\Sym^d(\Sch_\nu A\otimes B)$. Apply Cauchy to select $\Sch_\mu(\Sch_\nu A)\otimes\Sch_\mu B$. The shift $d$ ensures dominance of $\Lambda$, and Lemma~\ref{lem:face} gives the identity.
\end{proof}

\subsection{Restriction and stable plethysm}\label{sec:restriction}
So far we have changed the Schur functors while working inside a fixed homogeneous representation. The cubic construction can also be carried out in the whole symmetric algebra. Its Schur powers describe Littlewood restriction; a negative cocharacter makes the finitely many sectors needed for the cubic realization extremal in this larger representation.

For $\sigma\vdash N$, define $r^\sigma_\lambda=\dim\Hom_{S_N}([\sigma],\Sch_\lambda\C^N)$. Littlewood's restriction formula \cite{Littlewood58}, with $\mathcal H=\sum_{j\ge0}h_j$, is
\begin{equation}\label{eq:restriction}
 r^\sigma_\lambda=\ip{s_\lambda}{s_\sigma[\mathcal H]}.
\end{equation}
Indeed $\Sym^\bullet(V\otimes\C^N)\cong(\Sym^\bullet V)^{\otimes N}$ as a $\GL(V)\times S_N$-module, where $S_N$ permutes the factors. Cauchy on the left and Schur--Weyl on the right prove \eqref{eq:restriction} degree by degree; in particular no stability hypothesis is needed. This argument also shows that its coefficients are zero when $\ell(\lambda)>N$.

\begin{theorem}[Permutation invariants]\label{thm:inv}
For each $m\ge1$ put $N=1+3m+\binom{3m+1}{2}+D_m^+$. For every $\alpha,\beta,\gamma\vdash m$, define
\[
 \Xi=\Theta^++((3m+2)^{3m}),\qquad \Lambda=\Xi+(1^N),
\]
where $\Theta^+$ is from Corollary~\ref{cor:dual} and $\Xi$ is padded to length $N$. Then
\[
 g(\alpha,\beta,\gamma)=r^{(1^N)}_\Xi=r^{(N)}_\Lambda=\dim(\Sch_\Lambda\C^N)^{S_N}.
\]
\end{theorem}
\begin{proof}
Take the same $V=A\oplus B\oplus C$ as in the cubic proof but assign weights $(-6,-8,-9)$. On $\Sym^\bullet V$ the threshold $-23$ isolates $A\otimes B\otimes C$. Above it lie all degrees $0,1,2$ and the four cubic sectors used in Corollary~\ref{cor:dual}; degrees $\ge4$ have weight at most $-24$. The higher sector therefore has dimension $N-m$ and its determinant differs from the earlier cubic determinant by $(\det V)^{3m+2}$, from degrees $1,2$. Apply exterior saturation, then \eqref{eq:wedge} and Lemma~\ref{lem:face}. The coefficient of $s_\Xi$ in $e_N[\mathcal H]$ is $g(\alpha,\beta,\gamma)$; the partition is dominant and has length $3m\le N$. Equation~\eqref{eq:restriction} gives the sign-isotypic dimension. Twisting by $\det\C^N$, which restricts to sign, gives the invariant dimension.
\end{proof}

Positive formulas for particular trivial and sign restriction multiplicities are known \cite{NPPS24}; the general invariant-dimension problem is already singled out in \cite{NPPS21}. Theorem~\ref{thm:inv} realizes all Kronecker coefficients with the trivial symmetric-group label, so a polynomially verifiable positive rule for this family would solve the corresponding problem for Kronecker coefficients. Equivalently, by Cauchy, every Kronecker coefficient occurs as a Schur multiplicity in the multisymmetric algebra $\Sym(\C^N\otimes\C^N)^{S_N}$, where $S_N$ acts on the second factor (see \cite{Vaccarino} for the classical invariant ring).

More generally, the same construction realizes all coefficients of $s_\mu[h_b]$ for fixed $b\ge2$ and $\mu\vdash d$ in trivial restriction to one $S_N$. Take $A,E$ of dimensions $bd,d$, with weights $(-L,-L-1)$, $L=b+2$, on $Y=\Sym^\bullet(A\oplus E)$. The sector $\Sym^b A\otimes E$ lies immediately below all degrees $0,\ldots,b$ and $\Sym^{b+1}A$, and above all other sectors. If their combined dimension is $H$, choose $N=H+d$. Exterior saturation and Cauchy select $\Sch_\mu(\Sym^b A)\otimes\Sch_{\mu'}E$. The determinant of the higher sectors shifts both blocks by the common exponent from degrees $0,\ldots,b$, and shifts the $A$ block additionally by $\binom{bd+b}{b}\ge d$. Thus the shifted $(\lambda,\mu')$ is dominant and has length at most $N$. Formula~\eqref{eq:restriction}, followed by the same sign twist, proves the assertion, with polynomial unary overhead for fixed $b$.

We now fix the general linear label instead. Ordering the sectors by degree alone gives a realization of arbitrary outer Schur labels for symmetric-inner plethysm. Rectangular complementation in degree one and determinant saturation in the intermediate degrees put the desired coefficient at the minimum degree. This also makes the correction terms in the stable plethysm formula vanish.

In the notation of stable restriction (see Orellana--Zabrocki \cite{OZ} and Lee \cite{LeeFrob}), put
\[\bar r^\kappa_\tau=\lim_{N\to\infty}r^{(N-|\tau|,\tau)}_\kappa.\]
For stable plethysm (see Bowman--Paget--Wildon \cite{BPW}), write $\bar p(\tau,\kappa)$ for the eventual value of
\[
 \ip{s_{(MN-|\kappa|,\kappa)}}{s_{(N-|\tau|,\tau)}[h_M]}\quad(M,N\to\infty).
\]
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=0.4cm,y=0.4cm,font=\small]
\foreach \i/\len in {2/4,3/3,4/3,5/3,6/3,7/2,8/1}
  \foreach \c in {1,...,\len} \draw[black!40,line width=0.5pt] (\c-1,-\i) rectangle (\c,-\i+1);
\foreach \i/\s in {2/5,3/4} \foreach \c in {\s,...,8} \filldraw[fill=black!18,draw=black!40,line width=0.5pt] (\c-1,-\i) rectangle (\c,-\i+1);
\foreach \c in {1,...,9} \draw[black!40,line width=0.5pt] (\c-1,-1) rectangle (\c,0);
\draw[black!40,line width=0.5pt] (11,-1) rectangle (12,0) (10,-1) rectangle (11,0);
\draw[line width=0.9pt] (9,0) -- (0,0) -- (0,-8) -- (1,-8) -- (1,-7) -- (2,-7) -- (2,-6) -- (3,-6) -- (3,-2) -- (4,-2) -- (4,-1) -- (9,-1);
\draw[line width=0.9pt] (10,0) -- (12,0) -- (12,-1) -- (10,-1);
\draw[line width=0.5pt] (9.1,-1.1) -- (9.45,0.1) (9.55,-1.1) -- (9.9,0.1);
\draw[line width=0.9pt] (0,-1) -- (4,-1) (0,-3) -- (3,-3) (0,-6) -- (3,-6);
\draw[densely dashed,line width=0.7pt] (4,-1) -- (8,-1) -- (8,-3) -- (3,-3);
\node[fill=black!18,inner sep=1.5pt] at (6,-2) {$\lambda$};
\draw[decorate,decoration={brace,amplitude=4pt}] (0,0.3) -- (12,0.3) node[midway,above=4pt]{$L$};
\node[fill=white,inner sep=1pt] at (1.5,-4.5) {$(K^h)$};
\draw[decorate,decoration={brace,amplitude=3pt,mirror}] (0,-8.3) -- (8,-8.3) node[midway,below=3pt]{$c$};
\draw[densely dotted,line width=0.5pt] (8,-3) -- (8,-8.3);
\draw[decorate,decoration={brace,amplitude=3pt}] (-0.3,-3) -- (-0.3,-1) node[midway,left=4pt]{$r$};
\draw[decorate,decoration={brace,amplitude=3pt}] (-0.3,-6) -- (-0.3,-3) node[midway,left=4pt]{$h$};
\node[right] at (14,-0.5) {$\Sym^0$};
\node[right] at (14,-2) {$\Sym^1$}; \node[right] at (17.2,-2) {$(\Sch_\lambda\C^r)^*$};
\node[right] at (14,-4.5) {$\Sym^2$}; \node[right] at (17.2,-4.5) {$\det^K$};
\node[right] at (14,-7) {$\Sym^3$}; \node[right] at (17.2,-7) {$\Sch_\mu(\Sym^3\C^r)$};
\foreach \y in {-1,-3,-6} \draw[densely dotted,line width=0.5pt] (12.3,\y) -- (23.6,\y);
\end{tikzpicture}
\caption{The symmetric-group label $(L,\tau)$ of Theorem~\ref{thm:stable} for $b=3$, $r=2$, $\mu=(2,1)$, $\lambda=(5,4)$, $K=3$, $c=8$, so that $\tau=(4,3,3,3,3,2,1)$ and $\kappa=(17,17)$. Its blocks of rows are read against the degrees of $\Sym^\bullet\C^r$, with the resulting factors at the right up to determinants; here the coefficient is $1$.}
\label{fig:stable}
\end{figure}

\begin{theorem}[Stable plethysm and restriction]\label{thm:stable}
Let $b\ge2$, $\mu\vdash d\ge1$, $\lambda\vdash bd$. Choose integers $r\ge\ell(\lambda)$, $K\ge\mu_1$, $c\ge\lambda_1+K$, and pad $\lambda$ to length $r$. Put
\begin{align*}
 h&=\sum_{j=2}^{b-1}\binom{r+j-1}{j},&u&=\sum_{j=2}^{b-1}\binom{r+j-1}{j-1},\\
 T&=c+Ku,&\kappa&=(T^r),\quad\tau=(c-\lambda_r,\ldots,c-\lambda_1,K^h,\mu).
\end{align*}
Then
\[
 \ip{s_\lambda}{s_\mu[h_b]}=\bar r^\kappa_\tau=\bar p(\tau,\kappa).
\]
For fixed $b$, the map has polynomial unary overhead if $r,K,c$ are chosen polynomially in the input size. In fact the restriction and plethysm stabilize to this value whenever $M\ge rT$ and $N\ge rT+|\tau|$ (with $M$ irrelevant for restriction). For fixed $b,r$, taking $K=\mu_1$, $c=\lambda_1+K$ gives a homogeneous realization of the stretching ray $(t\lambda,t\mu)$.
\end{theorem}
\begin{proof}
Let $L=N-|\tau|$. Work in $r$ variables, and grade $Y=\Sym^\bullet\C^r$ by polynomial degree. Use the cocharacter $t\mapsto t^{-1}I$, so its maximal face is the minimum-degree component. The Schur label $(L,\tau)$ (Figure~\ref{fig:stable}) fills the degree-zero sector, selects the complement of $\lambda$ at degree one, saturates degrees $2,\ldots,b-1$ by rectangles of width $K$, and selects $\mu$ at degree $b$. Since $c-\lambda_1\ge K\ge\mu_1$ and $L\ge\tau_1$, the blocks are dominant. The degree is bounded below by $rT$: the degree-one contribution is $rc-bd$, the intermediate degrees contribute $rKu$, and the last block contributes $bd$. If $\ell(\mu)\le\dim\Sym^b\C^r$, the minimum-degree component given by \eqref{eq:block} is
\[
 (\det\C^r)^T\otimes(\Sch_\lambda\C^r)^*\otimes\Sch_\mu(\Sym^b\C^r).
\]
If $\ell(\mu)>\dim\Sym^b\C^r$, the excess rows must occupy strictly higher degrees; the component at $rT$ is zero, as is $\Sch_\mu(\Sym^b\C^r)$. In either case the multiplicity of $(\det\C^r)^T$ is the original plethysm coefficient. By \eqref{eq:restriction} it is $r^{(L,\tau)}_\kappa$, independently of $L\ge\tau_1$.

For stable plethysm expand the first row of Jacobi--Trudi:
\[
 s_{(MN-rT,\kappa)}=\sum_{j=0}^r(-1)^j h_{MN-rT+j}s_{\kappa/(1^j)}.
\]
The adjoint of multiplication by $h_{MN-rT+j}$ extracts degree $rT-j$ after substituting $1+X$ into a homogeneous symmetric function of degree $MN$. Since $h_M[1+X]=\sum_{i=0}^M h_i[X]$, and terms with $h_i$, $i>M$, have degree greater than $M\ge rT\ge rT-j$ and cannot contribute to degree $rT-j$, the coefficient in question is
\[
 \sum_{j=0}^r(-1)^j\ip{s_{\kappa/(1^j)}}{(s_{(L,\tau)}[\mathcal H])_{rT-j}}.
\]
We may evaluate in $r$ variables, since any Schur function occurring in $s_{\kappa/(1^j)}$ has its diagram contained in $\kappa$ by the Littlewood--Richardson rule. The minimum-degree computation kills every term with $j>0$ and evaluates the remaining term. The bounds ensure $L\ge\tau_1$, $MN-rT\ge T$, and that the two padded labels are partitions. Finally the displayed parameters scale homogeneously under the stated choice of $K,c$.
\end{proof}

Taking $b=3$, $r=3m$, $\mu=(1^{D_m^+})$, $\lambda=\Theta^+$, $K=1$, $c=3m^2+5m+2$, we obtain the single fixed rectangle
\[
 \kappa_m=((3m^2+8m+3)^{3m}),\qquad
 g(\alpha,\beta,\gamma)=\bar r^{\kappa_m}_{\tau}=\bar p(\tau,\kappa_m).
\]
Here $\kappa_m$ is independent of $\alpha,\beta,\gamma$. The uniformity extends to the entire table of fixed-degree symmetric-inner plethysm.

\begin{corollary}[A fixed stable rectangle]\label{cor:stabletable}
For $b\ge2$ and $d\ge1$ put
\[
 R_{b,d}=\left(\left((b+1)d+d\sum_{j=2}^{b-1}\binom{bd+j-1}{j-1}\right)^{bd}\right).
\]
For every $\mu\vdash d$, $\lambda\vdash bd$ there is an explicitly constructible partition $\tau$, with $(\mu,\lambda)\mapsto\tau$ injective for fixed $b,d$, such that
\[
 \ip{s_{t\lambda}}{s_{t\mu}[h_b]}=\bar r^{tR_{b,d}}_{t\tau}=\bar p(t\tau,tR_{b,d})\qquad(t\ge1).
\]
For fixed $b$, all base labels have size $O(d^b)$.
\end{corollary}
\begin{proof}
Take $r=bd$, $K=d$, $c=(b+1)d$ in Theorem~\ref{thm:stable}. These choices work for the entire table. The first $r$ parts of $\tau$ recover $\lambda$ by complementation, and the final block recovers $\mu$. Scaling $K,c,\lambda,\mu$ by $t$ with $r$ fixed proves the stretching identity. The binomial sums give the stated size bound.
\end{proof}

With unary encoding, positivity for trivial restriction and for each of the two rectangular stable families is therefore $\mathsf{NP}$-hard, and exact computation is $\#\mathsf P$-hard under parsimonious reductions: apply Theorem~\ref{thm:inv} to the Kronecker hardness reductions (\cite{IMW}, see also \cite[Section 1]{IPreduced}), or Corollary~\ref{cor:stabletable} with $b=3$ to the cubic plethysm reductions of \cite{FI}. In particular a positive polynomially verifiable counting rule for either rectangular stable family would give one for symmetric-inner plethysm at every fixed inner degree. The next section pursues the same principle of fixing labels within ordinary Kronecker and quadratic plethysm.

\section{Fixed labels and contractions}\label{sec:combine}
The rectangular complement used in the stable realization also works in a single tensor product. We use it here to transfer the dependence on the input labels to one output partition. For related rectangular Kronecker results see \cite{IPrect}.

The pairing is rectangular branching (Figure~\ref{fig:rect}):
\begin{equation}\label{eq:rectbranch}
\Sch_{(K^r)}(U\oplus W)\cong\bigoplus_{\eta\subseteq(K^r)}\Sch_\eta U\otimes\Sch_{\eta^c}W,\qquad \eta^c=(K-\eta_r,\ldots,K-\eta_1).
\end{equation}
Indeed, the Littlewood--Richardson coefficient $c^{(K^r)}_{\eta,\theta}$ vanishes unless both labels fit inside the rectangle. In dimension $r$ it is the multiplicity of $(\det\C^r)^K$ in $\Sch_\eta\C^r\otimes\Sch_\theta\C^r$. By Schur's lemma this multiplicity is one exactly when $\theta=\eta^c$, and is zero otherwise.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=0.5cm,y=0.5cm,font=\small]
\def\K{7}\def\r{4}
\foreach \i/\len in {1/5,2/4,3/2} \foreach \c in {1,...,\len} \fill[black!22] (\c-1,-\i) rectangle (\c,-\i+1);
\draw[black!40,line width=0.5pt] (0,0) grid[xstep=1,ystep=1] (\K,-\r);
\draw[line width=0.8pt] (0,0) rectangle (\K,-\r);
\draw[line width=1.3pt] (\K,0) -- (5,0) -- (5,-1) -- (4,-1) -- (4,-2) -- (2,-2) -- (2,-3) -- (0,-3) -- (0,-4);
\node[fill=black!22,inner sep=1.5pt] at (1.75,-1) {$\eta$};
\node[fill=white,inner sep=1.5pt] at (5.2,-2.7) {$\eta^c$};
\draw[decorate,decoration={brace,amplitude=4pt}] (0,0.25) -- (\K,0.25) node[midway,above=5pt]{$K$};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (-0.25,0) -- (-0.25,-\r) node[midway,left=5pt]{$r$};
\end{tikzpicture}
\caption{Rectangular branching \eqref{eq:rectbranch} for $K=7$, $r=4$: the label $\eta=(5,4,2,0)$ on $U$ forces $\eta^c=(7,5,3,2)$ on $W$, read from the opposite corner.}
\label{fig:rect}
\end{figure}
Together with \eqref{eq:block}, this allows us to fix two arguments of the Kronecker coefficient.

\begin{proposition}[Fixed tensor products]\label{prop:fixed}
For each $m\ge1$ there exist fixed partitions $R_m,T_m$ of a common size polynomial in $m$, with $R_m$ a square and $T_m$ having at most three distinct parts, such that every $g(\alpha,\beta,\gamma)$ of $S_m$ equals $g(R_m,T_m,F_m(\alpha,\beta,\gamma))$ for an explicit injective map. For each fixed length bound there is also a version in which the first label is a rectangle and all three labels are linear in $(\alpha,\beta,\gamma)$; it realizes every simultaneous stretching value $g(t\alpha,t\beta,t\gamma)$.
\end{proposition}
\begin{proof}
We first fix both arguments, then make one square. Fix $L\ge\max(\ell(\alpha),\ell(\beta),\ell(\gamma),1)$ and let $P=(3^{L^2-1},2^{L^2+2L+1},1^{3L^2+1})$, $Q=((5L+2)^L,(3L+2)^L)$, each of size $C_L=8L^2+4L$. Put
\begin{align*}
 F=\big(&5Lm-\alpha_L,\ldots,5Lm-\alpha_1,\;(4L-1)m,\\
       & (2Lm+\beta_i)_{i=1}^L,(Lm+\gamma_i)_{i=1}^L\big).
\end{align*}
Take $A=X\oplus E\oplus Y\oplus Z$, $B=U\oplus W$, with $E$ a line and all other blocks of dimension $L$. For weights $(2,1,0,-1)$ and $(1,0)$, the sectors of $A\otimes B$ in decreasing order, and their Schur factors after removal of determinant twists, are
\begin{center}\small
$\vcenter{\hbox{%
\begin{tabular}{clcl}\toprule
weight&sector&shift&factor\\\midrule
3&$X\otimes U$&$3m$&$(\Sym^m)^*$\\
2&$(X\otimes W)\oplus(E\otimes U)$&$2m$&$1$\\
1&$(Y\otimes U)\oplus(E\otimes W)$&$m$&$\Sch_{(m^L)}$\\
0&$(Y\otimes W)\oplus(Z\otimes U)$&$m$&$1$\\
$-1$&$Z\otimes W$&0&$\Sym^m$\\\bottomrule
\end{tabular}}}$\hspace{2.2em}\begin{tikzpicture}[font=\small,baseline=(current bounding box.center)]
\def\cw{2.05}
\newcommand{\cell}[6]{
  \filldraw[fill=#4,line width=0.5pt] (#1,#2) rectangle ++(\cw,-#3);
  \node at ($(#1,#2)+(0.5*\cw-0.12,-0.5*#3)$) {#6};
  \node[font=\scriptsize,anchor=north east,inner sep=1.5pt] at ($(#1,#2)+(\cw,0)$) {#5};}
\cell{0}{0}{0.75}{white}{3}{$(\Sym^m)^*$}
\cell{\cw}{0}{0.75}{white}{2}{}
\cell{0}{-0.75}{0.42}{white}{2}{}
\cell{\cw}{-0.75}{0.42}{black!18}{1}{}
\cell{0}{-1.17}{0.75}{black!18}{1}{$\Sch_{(m^L)}$}
\cell{\cw}{-1.17}{0.75}{white}{0}{}
\cell{0}{-1.92}{0.75}{white}{0}{}
\cell{\cw}{-1.92}{0.75}{white}{$-1$}{$\Sym^m$}
\node[above,inner sep=2pt] at (0.5*\cw,0) {$U$}; \node[above,inner sep=2pt] at (1.5*\cw,0) {$W$};
\node[left] at (0,-0.375) {$X$}; \node[left] at (0,-0.96) {$E$}; \node[left] at (0,-1.545) {$Y$}; \node[left] at (0,-2.295) {$Z$};
\end{tikzpicture}
\end{center}
These are the blocks of $mP$ in \eqref{eq:block}, drawn at the right with the weights in the corners and the middle sector shaded; the Schur functor in the middle is on $(Y\otimes U)\oplus(E\otimes W)$. After the indicated twists, the target on $X,Y,Z$ is $(\Sch_\alpha X)^*,\Sch_\beta Y,\Sch_\gamma Z$. Cauchy on the first and last factors therefore selects $(\Sch_\alpha U)^*$ and $\Sch_\gamma W$. The target on $U$ is trivial and that on $W$ is $(\det W)^m$. Rectangular branching forces the $E\otimes W$ label to be the complement of $\gamma$ in $(m^L)$, leaving $\Sch_\gamma(Y\otimes U)$ on the other summand and degree $(L-1)m$ on $E$. The required multiplicity is $g(\alpha,\beta,\gamma)$ by \eqref{eq:tensor}. Restoring the twists gives $(F,mQ)$, a dominant pair of the top weight. Thus $g(\alpha,\beta,\gamma)=g(mP,mQ,F)$ by Lemma~\ref{lem:face} and \eqref{eq:tensor}.

To make one fixed label square, apply Lemma~\ref{mix:lem:absorb} below (its proof uses only Lemmas~\ref{lem:face} and \ref{mix:lem:reservoir}) to $(a,b,c)=(F,mQ,mP)$, with $r=2L$, $q=\ell(P)=5L^2+2L+1$. For $L=m$ take $K=q(r+1)$; this is at least $(5L+2)m$, which bounds $F_1,(mQ)_1,(mP)_1$, and $qK\geq m|P|$. The third output label is square and the second has at most three distinct parts; by the symmetry of Kronecker coefficients we list the square first. For fixed $L$ instead take $K=(5L+2)m$, so that all labels scale linearly. The resulting labels recover $F$ and hence the input triple.

\end{proof}

Rectangular complementation also fixes the outer label of quadratic plethysm.

\begin{proposition}[Square outer partitions]\label{prop:squarequad}
For every $M\ge1$ put $Q_M=(5M^2+M)/2$. Every coefficient of $s_\mu[h_2]$ with $|\mu|\le M$ occurs in $s_{(Q_M^{Q_M})}[h_2]$ by an explicit polynomial-time map. Consequently a single square-outer quadratic plethysm contains the entire Kronecker table of $S_m$ for each $m$.
\end{proposition}
\begin{proof}
Let $A,C,E$ have dimensions $2M,M,1$ and weights $0,1,-1$. In $\Wedge^2(C\oplus A\oplus E)$ the positive sector is $\Wedge^2 C\oplus(C\otimes A)$ of dimension $Q_M-M$; the zero sector is $\Wedge^2 A\oplus(C\otimes E)$. With $Q=Q_M$, the square Schur functor therefore leaves $\Sch_{(Q^M)}$ on the zero sector. Rectangular branching selects $\Sch_\mu(\Wedge^2 A)$ by the $C$-label complementary to $\mu$. More explicitly, for $d=|\mu|$, $\lambda\vdash2d$, the target concatenation in order $C,A,E$ is
\[
 ((3M Q-\mu_{M+1-i})_{i=1}^M,\;(MQ+\lambda'_i)_{i=1}^{2M},\;MQ-d).
\]
Here the determinant shifts before complementation are $(3M-1)Q$ on $C$ and $MQ$ on $A$. The concatenation is dominant, since $2MQ\ge\mu_1+\lambda'_1$, and has the top weight. Its conjugate gives the desired coefficient by \eqref{eq:omega}.

For the last assertion use $\Wedge^2(A\oplus C\oplus E\oplus B)$ with dimensions $(m,m,1,m)$ and weights $(2,1,-1,-2)$. Its positive sectors have dimension $2m^2$ and determinant $(\det A)^{2m}(\det C)^{2m-1}E^m$; the threshold is $(A\otimes B)\oplus(C\otimes E)$. Rectangular branching on the remaining rectangle $(m^m)$ gives
\begin{equation}\label{eq:rectquad}
 g(\alpha,\beta,\gamma)=\ip{s_{\Psi'}}{s_{(m^{2m^2+m})}[h_2]},\quad
 \Psi=((2m^2+\alpha_i)_i,(2m^2-\gamma_{m+1-i})_i,2m^2-m,\beta).
\end{equation}
The symmetric-square construction in Theorem~\ref{thm:gradedquad} below gives the square $((2m^2+3m)^{2m^2+3m})$ directly and preserves the entire stretching algebra.
\end{proof}

\subsection{Two contractions}
A shared internal Schur label can be summed out using Schur's lemma. The following two identities illustrate this for classical multiplicities (Figure~\ref{fig:two}).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}
\coordinate (U1) at (0,1.5); \coordinate (V2) at (2.7,1.5); \coordinate (U2) at (2.7,0); \coordinate (V1) at (0,0);
\draw[line width=0.6pt] (V1) -- node[left=1pt]{$(\Sym^m)^*$} (U1) -- node[above=1pt]{$\Sym^m$} (V2) -- node[right=1pt]{$(\Sym^m)^*$} (U2);
\draw[line width=1.4pt] (U2) -- node[below=1pt]{$\Sch_\lambda$} (V1);
\foreach \p in {U1,V2,U2,V1} \draw[fill=white,line width=0.6pt] (\p) circle (2.2pt);
\node[above left=0pt] at (U1) {$U_1$}; \node[above right=0pt] at (V2) {$V_2$};
\node[below right=0pt] at (U2) {$U_2$}; \node[below left=0pt] at (V1) {$V_1$};
\foreach \x/\y in {0.28/1.24,2.42/1.24,2.42/0.28,0.28/0.28} {\node[font=\footnotesize] at (\x,\y) {$\eta$};}
\node at (1.35,-1.2) {$\sum_{\eta}g(\eta,\eta,\lambda)$};
\end{scope}
\begin{scope}[xshift=7.4cm,yshift=1.85cm]
\def\w{2.2}\def\v{1.1}\def\h{1.3}\def\g{0.75}
\draw[line width=0.6pt] (0,0) rectangle (\w,-\h);
\filldraw[fill=black!16,line width=0.6pt] (\w,0) rectangle (\w+\v,-\h);
\filldraw[fill=black!16,line width=0.6pt] (0,-\h) rectangle (\w,-\h-\g);
\draw[line width=0.6pt] (\w,-\h) rectangle (\w+\v,-\h-\g);
\node at (0.5*\w,-0.5*\h) {$\delta\otimes\delta$};
\node at (\w+0.5*\v,-0.5*\h) {$\epsilon$};
\node at (0.5*\w,-\h-0.5*\g) {$\eta$};
\node[above] at (0.5*\w,0.02) {$V$}; \node[above] at (\w+0.5*\v,0.02) {$L'$};
\node[left] at (-0.05,-0.5*\h) {$U$}; \node[left] at (-0.05,-\h-0.5*\g) {$L$};
\node[right] at (\w+\v+0.05,-0.5*\h) {$\alpha$};
\node[below] at (0.5*\w,-\h-\g-0.03) {$\beta$};
\node at (0.5*\w+0.5*\v,-3.05) {$\sum_{\delta,\epsilon,\eta}c^\alpha_{\delta,\epsilon}\,c^\beta_{\delta,\eta}\,c^\gamma_{\epsilon,\eta}$};
\end{scope}
\end{tikzpicture}
\caption{The active factors of Theorem~\ref{thm:rows} (left) and Theorem~\ref{thm:nl} (right). On the left each edge is a factor on the two spaces it joins, and one label $\eta$ runs around the cycle. On the right $\Sch_\gamma$ lies on the two shaded cells; the row $U$ has label $\alpha$ and the column $V$ has label $\beta$.}
\label{fig:two}
\end{figure}

\begin{theorem}[Character-table row sums]\label{thm:rows}
For $m\ge1$ and $\lambda\vdash m$, write $R_\lambda=\sum_{\rho\vdash m}\chi^\lambda(\rho)$. Define
\begin{align*}
 P&=((6m^2)^m,(2m^2)^m),\quad Q=((5m^2)^m,(3m^2)^m),\\
 \Gamma&=((4m)^{m^2-1},3m,\;3m,(2m)^{m^2-1},\\
 &\hspace{18mm}(m+\lambda_i)_{i=1}^m,m^{m^2-m},\;m^{m^2-1},0).
\end{align*}
Then $R_\lambda=g(P,Q,\Gamma)$.
\end{theorem}
\begin{proof}
The character of the conjugation action on $\C[S_m]$ at an element of cycle type $\rho$ is $z_\rho$, the order of its centralizer. Since the class has size $m!/z_\rho$, its contribution to the character inner product with $\chi^\lambda$ is exactly $\chi^\lambda(\rho)$. Decomposing $\C[S_m]$ as $\bigoplus_\eta [\eta]\otimes[\eta]^*$ gives $R_\lambda=\sum_{\eta\vdash m}g(\eta,\eta,\lambda)$. Manivel \cite[Theorem 1 and the preceding identities]{ManivelRect} relates such sums to stable rectangular Kronecker coefficients via matrix invariants. To contract the sum into one coefficient, take $A=U_1\oplus U_2$, $B=V_1\oplus V_2$ with all four blocks of dimension $m$ and weights $(3,0)$, $(1,0)$. The sectors of $A\otimes B$ are in lexicographic order $11,12,21,22$, of dimensions $m^2$. The four consecutive blocks of $\Gamma$ select respectively
\[
 \Sym^m(U_1\otimes V_1)^*,\quad\Sym^m(U_1\otimes V_2),\quad
 \Sch_\lambda(U_2\otimes V_1),\quad\Sym^m(U_2\otimes V_2)^*,
\]
up to determinant powers $4m,2m,m,m$. The product of determinant characters has precisely the pair of weights $(P,Q)$. The concatenations are dominant; all residual factors together have cocharacter weight zero. The multiplicity of $(P,Q)$ on the face is therefore the invariant dimension of the displayed tensor product. By Cauchy on the three symmetric powers and Schur's lemma at the four blocks, all internal labels must coincide, leaving $\sum_{\eta}g(\eta,\eta,\lambda)$. Lemma~\ref{lem:face} and \eqref{eq:tensor} finish the proof.
\end{proof}

The same principle applies to the stable orthogonal and symplectic tensor-product multiplicities \cite{GOY}.

\begin{theorem}[Newell--Littlewood numbers]\label{thm:nl}
For arbitrary partitions $\alpha,\beta,\gamma$, there are explicitly constructible partitions $P,Q,\Gamma$ of a common size polynomial in $|\alpha|+|\beta|+|\gamma|$ such that
\[
 N_{\alpha,\beta,\gamma}:=\sum_{\delta,\epsilon,\eta}c^\alpha_{\delta,\epsilon}c^\beta_{\delta,\eta}c^\gamma_{\epsilon,\eta}=g(P,Q,\Gamma).
\]
When $|\alpha|+|\beta|+|\gamma|$ is even, the construction can be chosen to satisfy $N_{t\alpha,t\beta,t\gamma}=g(tP,tQ,t\Gamma)$ for all positive integers $t$.
\end{theorem}
\begin{proof}
Put $d=(|\alpha|+|\beta|-|\gamma|)/2$, $e=|\alpha|-d$, and $f=|\beta|-d$. If a triangle inequality fails, take $((2),(2),(1,1))$, whose positive stretches all vanish. The same triple gives zero at degree one if the total size is odd. Otherwise $d,e,f$ are nonnegative integers. Choose $r\ge\max(1,\ell(\alpha),\ell(\beta),\ell(\gamma))$ and $K\ge\max(1,|\alpha|,|\beta|,|\gamma|)$. Set
\[
 P=((rK+\alpha_i)_{i=1}^r,f),\quad
 Q=((rK+\beta_i)_{i=1}^r,e),\quad
 \Gamma=(K+d,K^{r^2-1},\gamma).
\]
Let $A=U\oplus L$, $B=V\oplus L'$, with $\dim U=\dim V=r$ and $L,L'$ lines; give both decompositions weights $(1,0)$. The sectors are $U\otimes V$, $(U\otimes L')\oplus(L\otimes V)$, and $L\otimes L'$. By Lemma~\ref{lem:face}, after the determinant twist $(\det U\det V)^{rK}$ the face is
\[
 \Sym^d(U\otimes V)\otimes\Sch_\gamma((U\otimes L')\oplus(L\otimes V)).
\]
Cauchy and Littlewood--Richardson branching give the required multiplicity of $\Sch_\alpha U\otimes\Sch_\beta V$ with line degrees $f,e$: the common Cauchy label has size $d$, and the other two labels have sizes $e,f$. The displayed weights are dominant, have size $r^2K+d+|\gamma|$, and their combined cocharacter weight is $2(r^2K+d)+|\gamma|$, the top weight. All formulas scale with $t$ on even-total-size rays, including the empty triple.
\end{proof}

When $|\alpha|+|\beta|=|\gamma|$, the Newell--Littlewood number reduces to $c^\gamma_{\alpha,\beta}$. Both contractions above have polynomial unary overhead and can be composed with Theorem~\ref{thm:main}.

\section{From multiplicities to graded algebras}\label{sec:algebra}
To preserve multiplication we keep the weight sectors fixed and let the rectangular widths vary linearly with the degree.

For partitions of a common size, use the Kronecker stretching algebra of Sam and Snowden \cite{SamSnowden}:
\[
 \mathcal K_{\alpha,\beta,\gamma}=
 \bigoplus_{t\ge0}\operatorname{HW}_{t\alpha,t\beta}
 \Sch_{t\gamma}(A\otimes B),
\]
where the dimensions of $A,B$ are at least the lengths of $\alpha,\beta$. Multiplication is the Cartan product, and the degree-$t$ dimension is $g(t\alpha,t\beta,t\gamma)$. For $b\ge2$ define $\mathcal P^{(b)}_{\kappa,\Lambda}=\bigoplus_{t\ge0}\HW_{t\Lambda}\Sch_{t\kappa}(\Sym^b V)$ with the same convention. These are graded domains by the polynomial Cartan algebra realization (cf. \cite[Theorem 1.4]{SamSnowden}). Enlarging $A,B$ does not change the indicated highest-weight spaces or their products, since the padded weights have zero coordinates in the extra dimensions.

The exterior realization in Theorem~\ref{thm:main} fills each higher sector once. To preserve the multiplication, fill each sector by a rectangle whose width is the common size of the three labels. We give the construction for linear families, since we will need to keep track of several degrees simultaneously.

\begin{proposition}[Simultaneous rectangular cubic realization]\label{mix:prop:cubic}
Let $(\alpha(\xi),\beta(\xi),\gamma(\xi))$ be any integral linear family of partition triples of equal size $n(\xi)$, with fixed length bounds. The corresponding slice of a three-tensor highest-weight algebra is isomorphic, respecting its grading, to a slice of the Cartan algebra of $\Sym^3 V$ whose outer Schur labels are rectangular.
\end{proposition}
\begin{proof}
Pad the three factors to the same dimension $d\geq1$; call them $A,B,C$. In $V=A\oplus B\oplus C$ take weights $(3,1,0)$. The weight-four sector of $Y=\Sym^3 V$ is $A\otimes B\otimes C$, and the higher sectors are
\[
 \Sym^3 A,\quad \Sym^2 A\otimes B,\quad
 \Sym^2 A\otimes C,\quad A\otimes\Sym^2 B.
\]
Their sum $Y_>$ has dimension $H=\binom{d+2}{3}+3d\binom{d+1}{2}$, with determinant exponents
\[
 (u,v,w)=\left(3d^2+4d+1,\ 3\binom{d+1}{2},\ \binom{d+1}{2}\right)
\]
on $A,B,C$. Put
\begin{align*}
 \kappa(\xi)&=(n(\xi)^{H+1}),\\
 \Lambda(\xi)&=((un+\alpha_i)_{i=1}^d,(vn+\beta_i)_{i=1}^d,
                         (wn+\gamma_i)_{i=1}^d).
\end{align*}
These are partitions (with $\Lambda$ of size $3|\kappa|$). The maximal face of $\Sch_\kappa Y$ is $(\det Y_>)^n\otimes\Sym^n(A\otimes B\otimes C)$ by Lemma~\ref{lem:face}. Removing the twist leaves precisely the original three highest weights. The maps are compatible with Cartan multiplication, and the padding is linear in $\xi$. This proves the assertion for the entire slice, including its zero components. Enlarging the tensor factors before the construction does not change the polynomial highest-weight spaces, since the labels have zero entries in the new dimensions and the corresponding vectors use only the original tensor cells.
\end{proof}

\begin{theorem}[Rectangular cubic realization]\label{thm:gradedcubic}
For every $\alpha,\beta,\gamma\vdash m$, there are a rectangle $\kappa$ and a partition $\Lambda$ of $3|\kappa|$, constructible with polynomial unary overhead, such that
\begin{equation}\label{eq:gradedcubic}
 \mathcal K_{\alpha,\beta,\gamma}\cong
 \bigoplus_{t\geq0}\operatorname{HW}_{t\Lambda}\Sch_{t\kappa}(\Sym^3 V)
\end{equation}
as graded algebras. In particular, $g(t\alpha,t\beta,t\gamma)=\ip{s_{t\Lambda}}{s_{t\kappa}[h_3]}$ for every $t\geq0$.
\end{theorem}
\begin{proof}
Apply Proposition~\ref{mix:prop:cubic} to the ray $(t\alpha,t\beta,t\gamma)$ with $d=\max(\ell(\alpha),\ell(\beta),\ell(\gamma),1)$. By Cauchy applied to $(A\otimes B)\otimes C$, the $C$-highest-weight algebra of these degrees is $\bigoplus_t\Sch_{t\gamma}(A\otimes B)$ with Cartan multiplication: its degree products are the unique Cartan maps up to scalar, and the highest-weight lines multiply nontrivially in the symmetric algebra. Choosing the line in degree one and its powers fixes these scalars compatibly. Taking the remaining highest weights identifies this ray with $\mathcal K_{\alpha,\beta,\gamma}$. The formulas of the proposition give $|\kappa|=m(H+1)=O(md^3)$, so the unary overhead is polynomial.
\end{proof}

\subsection{Rectangular sections}\label{mix:sec:reservoir}
For inner degree two we need a threshold with a dual tensor factor. A rectangular Schur module supplies such a factor through its Grassmannian chart.

\begin{lemma}[Rectangular sections]\label{mix:lem:reservoir}
Let $Y,Z$ be vector spaces, $q=\dim Z>0$. For every $b\geq0$ there is a $\GL(Y)\times\GL(Z)$-equivariant injection
\[
 J_b:\Sch_{(b^q)}(Y\oplus Z)\otimes(\det Z)^{-b}
 \longrightarrow \Sym(Y\otimes Z^*).
\]
Its image contains every polynomial of degree at most $b$. Under the Cartan products and the indicated determinant twists, $J_{b+b'}(uv)=J_b(u)J_{b'}(v)$.
\end{lemma}
\begin{proof}
Use the rectangular subalgebra of the Cartan algebra of $Y\oplus Z$, generated by $\bigwedge^q(Y\oplus Z)$ with the Pl\"ucker relations. Let $\Delta$ be the Pl\"ucker coordinate of a basis wedge of $Z$. On the chart $\Delta\ne0$, ratios of single replacements of a basis vector of $Z$ by a vector of $Y$ give independent matrix entries transforming as $Y\otimes Z^*$. All other normalized Pl\"ucker coordinates are minors of this matrix. Dividing a degree-$b$ element by $\Delta^b$ therefore gives a polynomial in these entries. The chart is dense, so this map is injective. Every monomial of degree at most $b$ is obtained by multiplying at most $b$ single-replacement coordinates and filling the remaining factors with $\Delta$. Division is multiplicative and removes the character $(\det Z)^b$. Equivalently, the image has Cauchy summands $\Sch_\lambda Y\otimes\Sch_\lambda Z^*$ with $\lambda\subseteq(b^q)$, which include all summands of degrees at most $b$.
\end{proof}

A four-block symmetric square now gives the requisite threshold. Its height can be chosen independently of one of the three input length bounds.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
\def\w{2.05}\def\h{0.92}
\newcommand{\cell}[5]{
  \filldraw[fill=#3,line width=0.5pt] ({(#2-1)*\w},{-(#1-1)*\h}) rectangle ({#2*\w},{-#1*\h});
  \node at ({(#2-0.5)*\w-0.12},{-(#1-0.5)*\h-0.04}) {#4};
  \node[font=\footnotesize,anchor=north east,inner sep=2pt] at ({#2*\w},{-(#1-1)*\h}) {#5};}
\cell{1}{1}{black!16}{$\Sym^2A$}{$4$}
\cell{1}{2}{black!16}{$A\otimes C$}{$3$}
\cell{1}{3}{black!16}{$A\otimes E$}{$1$}
\cell{2}{2}{black!16}{$\Sym^2C$}{$2$}
\cell{2}{4}{white}{$C\otimes B$}{$-1$}
\cell{3}{3}{white}{$\Sym^2E$}{$-2$}
\cell{3}{4}{white}{$E\otimes B$}{$-3$}
\cell{4}{4}{white}{$\Sym^2B$}{$-4$}
\cell{1}{4}{white}{$A\otimes B$}{$0$}
\cell{2}{3}{white}{$C\otimes E$}{$0$}
\draw[line width=1.4pt] (3*\w,0) rectangle (4*\w,-\h) (2*\w,-\h) rectangle (3*\w,-2*\h);
\foreach \c/\t in {1/A,2/C,3/E,4/B} {\node[above] at ({(\c-0.5)*\w},0.02) {$\t$};}
\foreach \c/\t in {1/A,2/C,3/E,4/B} {\node[left] at ({(\c-1)*\w-0.05},{-(\c-0.5)*\h}) {$\t$};}
\end{tikzpicture}
\caption{The sectors of $\Sym^2(A\oplus C\oplus E\oplus B)$ in Theorem~\ref{thm:gradedquad}, with weights in the corners. The shaded sectors are saturated. The two outlined cells form the threshold; the rectangular section on them has coordinates in $A\otimes B\otimes C^*\otimes E^*$.}
\label{fig:symsq}
\end{figure}

\begin{theorem}[Rectangular quadratic realization]\label{thm:gradedquad}
Let $\alpha,\beta,\gamma\vdash k\ge1$ have lengths at most $a,c,b$, respectively, with $a,b,c\ge1$. Put
\[
 m=\binom{a+c+1}{2}+a+c,\qquad W\ge k,\qquad u=(a+c+2)W,\quad\kappa=(W^m),
\]
\[
 \Lambda=((u+\alpha_i)_{i=1}^a,(u-\beta_{c+1-i})_{i=1}^c,(a+c)W-k,(\gamma_i)_{i=1}^b).
\]
Then $\Lambda\vdash 2|\kappa|$ and $\mathcal K_{\alpha,\beta,\gamma}\cong\mathcal P^{(2)}_{\kappa,\Lambda}$ as graded algebras. In particular,
\[
 g(t\alpha,t\beta,t\gamma)=\ip{s_{t\Lambda}}{s_{t\kappa}[h_2]}\qquad(t\ge0).
\]
For fixed length bounds these formulas also give a multiplicative realization of any integral linear family of partition triples, with any integral linear choice of width $W\ge k$. The height $m$ is independent of $b$. In particular, for all triples of size $k$, taking $a=c=b=k$ and $W=m=2k^2+3k$ gives one square $(m^m)$ of size $O(k^4)$ for the entire table, preserving each stretching algebra.
\end{theorem}
\begin{proof}
Take $V=A\oplus C\oplus E\oplus B$ of dimensions $(a,c,1,b)$ with weights $(2,1,-1,-2)$ (Figure~\ref{fig:symsq}). In $\Sym^2V$ the positive sectors are $\Sym^2 A$, $A\otimes C$, $\Sym^2 C$ and $A\otimes E$, of total dimension $m-c$. Their determinant is
\[
 (\det A)^{a+c+2}(\det C)^{a+c+1}E^a.
\]
The zero sector is $Y\oplus Z$ with $Y=A\otimes B$ and $Z=C\otimes E$. Saturating the positive sectors by the rectangle of width $tW$ leaves $\Sch_{((tW)^c)}(Y\oplus Z)$, by Lemma~\ref{lem:face}. After removing also $(\det Z)^{tW}$, Lemma~\ref{mix:lem:reservoir} embeds this threshold algebra into $\Sym(A\otimes B\otimes C^*\otimes E^*)$ and contains all polynomials of degree at most $tW$. The specified $E$-weight forces degree exactly $tk\le tW$; the remaining target weights are $t\alpha$, $(t\beta)^\vee$, and $t\gamma$ on $A,C,B$. A basis identification $C^*\cong C$ together with the inverse-transpose automorphism conjugated by the reversing permutation matrix preserves the upper Borel and sends the highest-weight label $t\beta$ to $(t\beta)^\vee$. Thus the residual algebra is the slice of $\Sym(A\otimes B\otimes C)^{U_A\times U_B\times U_C}$ with labels $(t\alpha,t\gamma,t\beta)$, the $E^*$-character being determined by the degree. Permuting the tensor factors and using Cauchy as in Theorem~\ref{thm:gradedcubic} identifies this slice with $\mathcal K_{\alpha,\beta,\gamma}$, with multiplication preserved.

Restoring the twists gives $t\Lambda$. The blocks are dominant: $u-\beta_1\ge u-k\ge(a+c)W-k\ge\gamma_1$ and $u+\alpha_a\ge u-\beta_c$. Their sum is $2tmW$ and their cocharacter weight is the top weight, as follows by summing the contributions of the positive sectors (the zero sector contributes zero). Both face extraction and the chart map are multiplicative; all twists are linear in $W$. This proves the graded and simultaneous assertions.
\end{proof}

The fixed rectangle in Section~\ref{sec:restriction} can now be made homogeneous for an entire Kronecker table. For triples of size $n$, take $a=b=c=k=W=n$ in Theorem~\ref{thm:gradedquad}, so that its output label has $3n+1$ parts. Then apply Theorem~\ref{thm:stable} with inner degree two, rank $3n+1$, width parameter $K=n$ and parameter $(2n+4)n$ in place of its $c$. This gives the rectangle
\[
 R_n=((2n^2+4n)^{3n+1})
\]
independent of the input triple. Each $\alpha,\beta,\gamma\vdash n$ has an explicit label $\tau$ with
\[
 g(t\alpha,t\beta,t\gamma)=\bar r^{tR_n}_{t\tau}=\bar p(t\tau,tR_n)\qquad(t\ge1).
\]
Thus the same fixed stable shape realizes the entire family of Kronecker stretching functions, with cubic unary overhead in the base size $n$.

The chart argument also absorbs an arbitrary outer Schur label without changing the inner degree.
\begin{corollary}[Square outer stretching algebras]\label{cor:generalsquare}
Fix $b\ge2$ and $d\ge1$. There is a square $\kappa=(K^K)$, independent of $\mu\vdash d$ and $\lambda\vdash bd$, with $K=O_b(d^b)$, and an explicit partition $\Lambda$ such that
\[
 \mathcal P^{(b)}_{\mu,\lambda}\cong\mathcal P^{(b)}_{\kappa,\Lambda}
\]
as graded algebras.
\end{corollary}
\begin{proof}
Take $V=C\oplus A\oplus E$ of dimensions $d,bd,1$ with weights $b-1,0,-1$. In $\Sym^b V$ the threshold is $Y\oplus Z=\Sym^b A\oplus(C\otimes E^{b-1})$. The positive sectors together with $Z$ consist of all monomials containing a $C$ factor; let $K$ be their total dimension. Thus
\[
 K=\binom{(b+1)d+b}{b}-\binom{bd+b}{b}.
\]
Write their determinant as $(\det C)^p(\det A)^q E^q$. The equality of the last two exponents follows by symmetry in the $A,E$ variables, and $p-q=\binom{bd+b}{b-1}$ by subtracting the determinant of the $C$-free sector from that of $\Sym^b V$. Set
\[
 \Lambda=((Kp-\mu_{d+1-i})_{i=1}^d,(Kq+\lambda_i)_{i=1}^{bd},Kq-(b-1)d).
\]
This is dominant since $K\ge bd$, $p-q\ge2$, and $q\ge1$. Saturating the positive sectors at width $tK$ leaves the rectangle $((tK)^d)$ on $Y\oplus Z$. Removing the determinant and applying Lemma~\ref{mix:lem:reservoir} gives polynomial coordinates in $\Sym^b A\otimes C^*\otimes E^{-(b-1)}$; the line character forces degree $td\le tK$. Cauchy and the dual $C$-label select $\Sch_{t\mu}(\Sym^b A)$, with its Cartan product by the same normalization as in Theorem~\ref{thm:gradedcubic}. The remaining $A$-label selects $t\lambda$. The displayed label has the top cocharacter weight and size $bK^2$, so Lemma~\ref{lem:face} proves the graded isomorphism.
\end{proof}

\section{From mixed tensors to three tensors}\label{mix:sec:main}
The rectangular threshold supplies dual factors through an affine chart on a Grassmannian. Taking invariants contracts a covariant auxiliary factor against a contravariant one. We use this to construct mixed tensors of arbitrary order within a single tensor grid. The essential requirements are exact isolation of the interactions by one additive cocharacter and a capacity bound linear in the prescribed grading.

Fei \cite{FeiI,FeiII} relates Kronecker multiplicities to semi-invariants of flagged Kronecker quivers. Meir's universal invariant rings \cite{Meir,MeirHilbert} also organize mixed-tensor invariants and their Hilbert functions. Tensor-isomorphism reductions to order three are studied in \cite{FGS,GQ}. Here we seek an isomorphism onto a linear graded slice of an ordinary three-tensor branching algebra, rather than a reduction of orbit equivalence.

\subsection{The realization theorem}
All vector spaces and algebras are over $\C$. Let
\[
 G=\prod_{i=1}^s\GL(V_i),\qquad
 M=\bigoplus_{a=1}^N M_a,\qquad
 M_a=\bigotimes_{j=1}^{k_a} V_{i(a,j)}^{\varepsilon_{a,j}},
 \quad V^+=V,\quad V^-=V^*.
\]
Repeated factors are allowed. A tensor of order zero means a trivial line. A commuting torus $T$ is allowed to act on each $M_a$ by a character. This includes separate polynomial degrees for the summands, as well as their linear combinations. We take $\Sym(M)$ rather than $\C[M]$ as our convention; the latter is $\Sym(M^*)$, which belongs to the same class.

Put $U=\prod_i U_{V_i}$. The algebra $\Sym(M)^U$ is graded by the lattice $\Lambda$ of integral weights of the diagonal tori of $G$ and the characters of $T$. We write $H_\lambda$ for its component of weight $\lambda$; a nondominant general linear weight gives the zero space. Let $L$ be a lattice, $\sigma\subset L_\mathbb R$ a pointed rational polyhedral cone spanning $L_\mathbb R$, and $j:L\hookrightarrow\Lambda$ an integral linear injection. Assume that the general linear parts of $j(\xi)$ are dominant for $\xi\in\sigma$, and that
\[
 R=\bigoplus_{\xi\in\sigma\cap L}H_{j(\xi)},\qquad R_0=\C,
\]
with each component finite-dimensional. We refer to this as a positively graded slice. The lattice can be restricted to the span of the support if desired. For $G$-invariants one prescribes zero general linear weights; for $\SL$-invariants one prescribes determinant weights and retains their character grading. For a grading on $\Sym(M)^G$ induced by $T$, take the cone generated by its support and its saturated lattice in the character lattice. Positivity means that a linear functional is strictly positive on the nonzero support. These conventions specify exactly which multigradings are retained.

\begin{theorem}\label{mix:thm:main}
For every positively graded slice $R$ as above there exist a positive integral linear functional $\ell$ on $\sigma\setminus\{0\}$, fixed partitions $P,Q$ of the same size with $P$ a square, and an integral linear map $\Gamma$ from $L$ to a fixed partition-label lattice, such that for every $\xi\in\sigma\cap L$,
\[
 F(\xi)=\bigl(\ell(\xi)P,\ell(\xi)Q,\Gamma(\xi)\bigr)
\]
is a triple of partitions of equal size. The map $F$ is injective, and for fixed finite-dimensional spaces $A,B,C$ there is an isomorphism of $L$-graded algebras
\begin{equation}\label{mix:eq:main}
 R\ \cong\ \bigoplus_{\xi\in\sigma\cap L}\B(A,B,C)_{F(\xi)}.
\end{equation}
In particular,
\begin{equation}\label{mix:eq:dimensions}
 \dim R_\xi=g\bigl(\ell(\xi)P,\ell(\xi)Q,\Gamma(\xi)\bigr).
\end{equation}
The formula holds also at every lattice hole of the support. The isomorphism preserves the given grading and multiplication, without dilation or passage to a Veronese algebra.
\end{theorem}
Here stretching a square refers to multiplying its parts; its height stays fixed. Thus $\ell(\xi)P$ is rectangular for every positive degree. Neither the ranks nor $P,Q$ depend on $\xi$. The construction is explicit once a finite homogeneous generating set for the source slice, or a bound on its fine degrees, is supplied. No polynomial bound on these ranks in the tensor order is asserted.

\begin{corollary}\label{mix:cor:ray}
Every compatibly positively singly graded mixed tensor invariant algebra $R=\Sym(M)^G$ with $R_0=\C$ and finite-dimensional pieces is isomorphic to a Kronecker stretching algebra
\[
 R\cong\K_{\tilde P,\tilde Q,\gamma}:=
 \bigoplus_{t\geq0}\HW_{t\tilde P,t\tilde Q}\Sch_{t\gamma}(A\otimes B),
\]
with a rectangular first label. For a primitive positive degree parameter on a ray, the rectangle may be chosen square at degree one by taking $\ell(t)=t$.
\end{corollary}
If the support consists only of degree zero, the same assertion follows, for example, from $g((2t,2t),(4t),(3t,t))=0$ for $t>0$. Otherwise use the theorem on the full degree ray (including its holes). The proof below also permits any chosen positive integral $\ell$, so its value on the positive generator can be one.

\subsection{Contractions and additive cell weights}\label{mix:sec:cycles}
The rectangular section lemma leaves a bound on the polynomial degree of each interaction. We will eventually choose this bound uniformly in the prescribed grading. For the moment, we work with the full polynomial algebras, so that the contractions can be described without reference to the target Schur labels.

\subsubsection{Contraction through a cycle}
The following elementary consequence of the first and second fundamental theorems for $\GL$ will be useful. For spaces $D,E,F$, the invariant algebra
\begin{equation}\label{mix:eq:fft}
 \bigl(\Sym(D\otimes E^*)\otimes\Sym(E\otimes F)\bigr)^{\GL(E)}
\end{equation}
is generated by the pairwise contractions, parametrized by $D\otimes F$. The relations are the minors of size $\dim E+1$ of the contraction matrix. In particular, if $\dim E\geq\min(\dim D,\dim F)$, the natural contraction map from $\Sym(D\otimes F)$ is an isomorphism. One can see the absence of relations by factoring every matrix of the indicated size through $E$. The isomorphism respects the two polynomial degrees on the left: a degree-$d$ polynomial on the right has degree $d$ in both factors. We use this standard invariant-theoretic form of matrix multiplication \cite{Weyl,Procesi}.

Let $B_1,\ldots,B_m$ be a list of spaces, with repetitions in subsequent tensor products allowed. Consider a cycle of $r$ private row spaces $E_j$, with $E_{r+1}=E_1$, and two lists of column indices $p_j,q_j$. Form the interactions
\begin{equation}\label{mix:eq:cycle}
 W_j=(E_j\otimes B_{p_j})\otimes(E_{j+1}\otimes B_{q_j})^*.
\end{equation}
Choose $E_1$ a line. Choose the remaining row dimensions large enough for successive contractions (the product of all external dimensions $\dim B_{p_j}\dim B_{q_j}$ is a sufficient bound for each).
\begin{lemma}\label{mix:lem:contraction}
There is a column-group equivariant algebra isomorphism
\[
 \left(\bigotimes_{j=1}^r\Sym(W_j)\right)^{\prod_j\GL(E_j)}
 \cong\Sym\left(\bigotimes_{j=1}^r(B_{p_j}\otimes B_{q_j}^*)\right).
\]
The degree on the right equals the degree in each interaction on the left (Figure~\ref{fig:contraction}).
\end{lemma}
\begin{proof}
Eliminate $E_2,E_3,\ldots,E_r$ in turn by \eqref{mix:eq:fft}, combining the two incident factors into a single polynomial algebra at each step. The dimension bound ensures there are no determinantal relations in these steps: the already combined prefix, apart from its last internal factor, has dimension at most the product bound since $E_1$ is a line. The final tensor has factors $E_1$ and $E_1^*$, which cancel canonically. The remaining row action is trivial. The degree assertion follows from the central scalar actions of the row groups. The construction is equivariant for the external groups before identifying any repeated column spaces, and hence also after such identification.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,
  int/.style={circle,fill=black,minimum size=0.17cm,inner sep=0pt}]
\begin{scope}
\foreach \j/\x in {1/0,2/1.9,3/3.8}{
  \draw[line width=0.6pt] (\x,0) -- (\x,0.85) node[above,inner sep=1.5pt]{$B_{p_\j}$};
  \draw[line width=0.6pt] (\x,0) -- (\x,-0.85) node[below,inner sep=1.5pt]{$B_{q_\j}^{*}$};}
\draw[line width=0.6pt] (0,0) -- node[above,inner sep=2pt]{$E_2$} (1.9,0) -- node[above,inner sep=2pt]{$E_3$} (3.8,0);
\draw[densely dashed,line width=0.6pt] (3.8,0) to[out=0,in=0,looseness=1.25] (3.8,-1.75) -- node[below,inner sep=2pt]{$E_1$} (0,-1.75) to[out=180,in=180,looseness=1.25] (0,0);
\foreach \j/\x in {1/0,2/1.9,3/3.8} {\node[int] at (\x,0) {};}
\node[font=\footnotesize,anchor=south east,inner sep=2.5pt] at (0,0) {$W_1$};
\node[font=\footnotesize,anchor=north west,inner sep=2.5pt] at (1.9,0) {$W_2$};
\node[font=\footnotesize,anchor=south west,inner sep=2.5pt] at (3.8,0) {$W_3$};
\end{scope}
\draw[-{Stealth[length=1.8mm]},line width=0.6pt] (5.75,-0.2) -- node[above,font=\footnotesize]{$\prod_j\GL(E_j)$} (7.55,-0.2);
\begin{scope}[xshift=10.0cm]
\foreach \j/\x in {1/-1.3,2/0,3/1.3}{
  \draw[line width=0.6pt] (0,0) -- (\x,0.85) node[above,inner sep=1.5pt]{$B_{p_\j}$};
  \draw[line width=0.6pt] (0,0) -- (\x,-0.85) node[below,inner sep=1.5pt]{$B_{q_\j}^{*}$};}
\node[int,minimum size=0.26cm] at (0,0) {};
\end{scope}
\end{tikzpicture}
\caption{Lemma~\ref{mix:lem:contraction} for $r=3$. Each $W_j$ has two row legs and two column legs; taking invariants under the row groups contracts the internal edges and leaves one tensor with all six column legs. The dashed edge $E_1$ is a line.}
\label{fig:contraction}
\end{figure}

\subsubsection{Balancing by lines}
The contraction lemma is independent of how the two cells of an interaction are situated in a weight diagram. To situate them on one cocharacter face, write the formal row weights as $a_j$ and the column weights as $p_j,q_j$. Equal weights of the two cells require $a_j+p_j=a_{j+1}+q_j$. Summing around the cycle forces $\sum_j p_j=\sum_j q_j$. An arbitrary mixed tensor need not satisfy this identity. We enforce it by adding lines, whose character twists can be recovered from the prescribed highest weights.

We now specify the column spaces and their formal weights. First include the standard spaces of $G$ and the lines corresponding to a basis of characters of the extra torus $T$. Thus the tensor factors for a summand can incorporate its character of $T$ using repeated lines and dual lines. Refer to these as the original columns $B_i$, and use independent formal weights $b_i$ for them. Add a shadow line $D_i$ of weight $b_i+\delta$ for every original column, and two lines $S,S'$ of weights $s,s+\delta$. The symbols $s,\delta,b_i$ are independent. Replace each original factor $B_i$ by
\begin{equation}\label{mix:eq:shadow}
 B_i\otimes S'\otimes D_i^*\otimes S^*,
\end{equation}
and each dual factor by the dual of this expression. These replacements introduce only one-dimensional character twists. The sum of the formal weights of the covariant factors equals that of the contravariant factors in each replacement. An empty tensor can first be expressed as $B_0\otimes B_0^*$ with $B_0$ a private line of prescribed weight zero in the representation (its formal cell weight is independent). If necessary, such a line and its shadow are included among the columns. It adds no nontrivial action to the source. Under the standing assumption $R_0=\C$ a summand with trivial action of $G\times T$ cannot occur, and an empty tensor with a nontrivial character of $T$ already acquires line factors from $T$; the device is only needed for slices considered before that assumption is imposed.

In a prescribed original highest weight $(\lambda_i)_i$, let $w_i=\sum_j(\lambda_i)_j$, where for a line this is simply its character exponent. The induced shadow weights are
\begin{equation}\label{mix:eq:shweights}
 D_i:-w_i,\qquad S:-\sum_i w_i,\qquad S':\sum_i w_i.
\end{equation}
These weights depend only on the original highest weights and characters, even when the separate tensor degrees are not prescribed. This follows because the scalar center acts on each mixed tensor by its net number of standard factors, and the extra characters in \eqref{mix:eq:shadow} use exactly those same numbers.

Write $\widetilde\lambda$ for the combined list of original and shadow weights, with zero weights on further auxiliary columns. It satisfies two identities, as a formal identity in the cell weights $b(B)$:
\begin{equation}\label{mix:eq:balance}
 \sum_B |\widetilde\lambda_B|=0,\qquad
 \sum_B b(B)|\widetilde\lambda_B|=0,
\end{equation}
where $|\lambda|$ means the sum of the entries, also for rational weights. Both follow immediately from \eqref{mix:eq:shweights}.

\subsubsection{Two cells of the same weight}
The balance identity allows the row weights to be defined recursively. It does not yet rule out a third cell at the same weight, which would introduce an unwanted tensor factor into a rectangular section. We separate the intended pairs by introducing independent marker coordinates (Figure~\ref{fig:marker}). The key is to use each marker once on either side of the contraction, so it disappears from the resulting tensor.
\begin{lemma}[Marker cycle]\label{mix:lem:marker}
Suppose $P_1,\ldots,P_h$ and $Q_1,\ldots,Q_h$ are lists from a finite set of distinct formal column weights, with $h\geq2$, $\sum P_i=\sum Q_i$ and $P_1\ne Q_h$. Enlarge the columns by independent marker lines of weights $z_1,\ldots,z_h$. There exist $2h$ distinct row weights and two column lists $p,q$ such that $a_j+p_j=a_{j+1}+q_j$ cyclically, every chosen color has exactly these two cells, and all chosen colors are distinct. The resulting tensor in Lemma~\ref{mix:lem:contraction} has precisely the original $P$ factors and dual $Q$ factors, with marker characters cancelling.
\end{lemma}
\begin{proof}
Set
\[
 p=(z_1,\ldots,z_h,P_1,\ldots,P_h),\quad
 q=(Q_1,\ldots,Q_h,z_1,\ldots,z_h),\quad
 a_1=0,\quad a_{j+1}=a_j+p_j-q_j.
\]
The row cycle closes by the sum condition. The marker supports of the $2h$ rows are the proper prefixes of $\{1,\ldots,h\}$ (including the empty prefix) and its nonempty suffixes (including the full suffix). They are distinct for $h\geq2$. A selected color in the first half has marker support a nonempty prefix; one in the second half has support a nonempty suffix. For either type, a cell with a nonmarker column must be on the unique row with precisely that marker support, and its column is uniquely determined. A cell with a marker column must use a row whose support is obtained by deleting that marker, with no repeated marker coordinate. For a proper prefix or proper suffix there is exactly one such row, including the empty row for a singleton. At full support there are exactly two candidate marker cells, from the prefix of length $h-1$ and the suffix of length $h-1$. The formal weights of the two full-support selected colors differ by $P_1-Q_h$, so these candidates belong to distinct sectors. This proves exact isolation, including distinctness of the selected colors. The markers occur once on each side of the contracted tensor and are lines, so cancel equivariantly.
\end{proof}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,x=2.1cm,y=0.86cm]
\newcommand{\cellat}[4]{
  \filldraw[fill=black!14,line width=0.5pt] (#2-1,-#1) rectangle (#2,-#1+1);
  \node[font=\footnotesize] at (#2-0.5,-#1+0.42) {#3};
  \node[font=\scriptsize,anchor=north west,inner sep=2pt] at (#2-1,-#1+1) {#4};}
\draw[line width=0.5pt] (0,0) grid[xstep=1,ystep=1] (4,-4);
\cellat{1}{1}{$z_1$}{$1$}  \cellat{2}{3}{$z_1$}{$1^*$}
\cellat{2}{2}{$z_1+z_2-b_1$}{$2$} \cellat{3}{4}{$z_1+z_2-b_1$}{$2^*$}
\cellat{3}{3}{$z_1+z_2-b_2$}{$3$} \cellat{4}{1}{$z_1+z_2-b_2$}{$3^*$}
\cellat{4}{4}{$z_2$}{$4$}    \cellat{1}{2}{$z_2$}{$4^*$}
\foreach \c/\t in {1/{$z_1$},2/{$z_2$},3/{$b_1$},4/{$b_2$}} {\node[above] at (\c-0.5,0.02) {\t};}
\foreach \i/\w in {1/{$0$},2/{$z_1-b_1$},3/{$z_1+z_2-b_1-b_2$},4/{$z_2-b_2$}} {\node[left] at (-0.05,-\i+0.5) {\w};}
\end{tikzpicture}
\caption{The marker cycle of Lemma~\ref{mix:lem:marker} for $h=2$ and $P=Q=(b_1,b_2)$, with row and column weights in the margins. The interaction $W_j$ occupies the cells $j$ and $j^*$, and no other cell has the same weight.}
\label{fig:marker}
\end{figure}

For each summand, the balanced tensor of \eqref{mix:eq:shadow} has at least two positive and two negative factors. Their weights can be ordered with $P_1\ne Q_h$: in a single replacement the positive list contains two distinct column weights, so a positive entry different from a chosen negative entry exists. The same holds for dual replacements. Apply Lemma~\ref{mix:lem:marker} separately to every summand, using private markers and row spaces. An independent formal shift added to every row of a given cycle separates its colors from those of all other cycles. Marker lines of other cycles cannot create an additional cell of a selected color, since they would introduce a foreign marker coordinate. Choose a final extra row $E_*$ of dimension one, with an independent shift. Every cell of this row is isolated from every other cell in its own sector, since the column weights are distinct and the shift does not occur elsewhere. Specialize all formal parameters simultaneously to integers off the finite union of hyperplanes corresponding to forbidden coincidences. Such a specialization exists (one may substitute distinct sufficiently large powers of an integer). The resulting actual cocharacter has distinct row weights, distinct column weights, exactly two cells in each interaction sector, and isolated cells in the extra row. Order the rows and columns by decreasing weights.

\subsection{The graded algebra realization}\label{mix:sec:mainproof}
The cycles give the desired mixed tensor representation, and the marker construction places its interactions in separate sectors of one tensor grid. It remains to choose their rectangular labels, and to impose the original highest weights. Both steps must be uniform in the degree: a separate choice of padding at each degree would lose the algebra structure. The padding observation of Section~\ref{sec:faces} has a uniform form for this purpose.

If $L=0$, Theorem~\ref{mix:thm:main} is the degree-zero realization of $\C$ by the empty partition triple, with $\ell=0$ and any fixed square $P$ and equal-size $Q$. Assume henceforth $L\ne0$. Let the degrees $\xi$ range over the integral points of the pointed rational polyhedral cone $\sigma$, and choose an integral linear functional $\ell$ strictly positive on its nonzero points. Suppose rational Schur factors $\Sch_{\eta^{[c]}(\xi)}E_c$ are desired, with dominant weights whose entries are linear in $\xi$. Let $K_c$ be positive decreasing integers. Adding $K_c\ell(\xi)$ to every part of $\eta^{[c]}(\xi)$ makes their concatenation a polynomial partition if the gaps and the smallest shift are sufficiently large. Indeed, on the compact set $\{\xi\in\sigma:\ell(\xi)=1\}$ all the entries are bounded. This realizes the desired factors up to the determinant character
\begin{equation}\label{mix:eq:padding}
 \prod_c(\det E_c)^{K_c\ell(\xi)}.
\end{equation}
The determinant character is known and linear in the degree. This observation applies equally to unused sectors by putting their rational labels equal to zero.

\subsubsection{Uniform capacity}
The algebra $\Sym(M)^U$ is finitely generated, by finite generation for maximal unipotent invariants \cite{Grosshans}. The slice $R$ is also finitely generated, with generators homogeneous in both its given degrees and the separate polynomial degrees of all tensor summands. Here is one way to see this: choose generators of the highest-weight algebra homogeneous for the full torus and fine degree grading. Their monomials whose full weights lie in $j(L)\cap j(\sigma)$ span the slice. The set of their exponent vectors is a rational polyhedral cone intersected with an integral lattice (allowing finite-index sublattices), and is a finitely generated monoid by Gordan's lemma. The images of its monomial generators generate $R$. The assumption $R_0=\C$ ensures that any nonconstant homogeneous generator has positive $\ell$-degree. Consequently there is an integer $M_0\geq1$ such that, for all $\xi\in\sigma\cap L$, every fine polynomial degree of a nonzero homogeneous vector of $R_\xi$ is at most $M_0\ell(\xi)$. To obtain $M_0$ bound the ratios of the generator degrees in every summand to their positive $\ell$-degrees; the inequalities extend to products and hence to the components they span. Set
\begin{equation}\label{mix:eq:capacity}
 b(\xi)=M_0\ell(\xi).
\end{equation}
Here the bound concerns all fine homogeneous components, including when several fine degrees contribute to a single $R_\xi$. The same bound applies to every interaction in the corresponding cycles, by Lemma~\ref{mix:lem:contraction}. Thus rectangular sections of capacity $b(\xi)$ suffice for every contributing fine degree, not just for a dense open set of parameters.

\subsubsection{Choosing the Schur factors}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,x=1.12cm,y=0.56cm]
\fill[black!14] (4,0) rectangle (5,-1); \node[font=\footnotesize] at (4.5,-0.5) {$1$};
\fill[black!14] (1,-1) rectangle (2,-2); \node[font=\footnotesize] at (1.5,-1.5) {$1^*$};
\fill[black!14] (5,-1) rectangle (6,-2); \node[font=\footnotesize] at (5.5,-1.5) {$2$};
\fill[black!14] (2,-2) rectangle (3,-3); \node[font=\footnotesize] at (2.5,-2.5) {$2^*$};
\fill[black!14] (0,-2) rectangle (1,-3); \node[font=\footnotesize] at (0.5,-2.5) {$3$};
\fill[black!14] (4,-3) rectangle (5,-4); \node[font=\footnotesize] at (4.5,-3.5) {$3^*$};
\fill[black!14] (3,-3) rectangle (4,-4); \node[font=\footnotesize] at (3.5,-3.5) {$4$};
\fill[black!14] (5,0) rectangle (6,-1); \node[font=\footnotesize] at (5.5,-0.5) {$4^*$};
\fill[black!28] (6,-4) rectangle (7,-5); \node[font=\footnotesize] at (6.5,-4.5) {$1'$};
\fill[black!28] (0,-5) rectangle (1,-6); \node[font=\footnotesize] at (0.5,-5.5) {$1'^{*}$};
\fill[black!28] (7,-5) rectangle (8,-6); \node[font=\footnotesize] at (7.5,-5.5) {$2'$};
\fill[black!28] (3,-6) rectangle (4,-7); \node[font=\footnotesize] at (3.5,-6.5) {$2'^{*}$};
\fill[black!28] (1,-6) rectangle (2,-7); \node[font=\footnotesize] at (1.5,-6.5) {$3'$};
\fill[black!28] (6,-7) rectangle (7,-8); \node[font=\footnotesize] at (6.5,-7.5) {$3'^{*}$};
\fill[black!28] (2,-7) rectangle (3,-8); \node[font=\footnotesize] at (2.5,-7.5) {$4'$};
\fill[black!28] (7,-4) rectangle (8,-5); \node[font=\footnotesize] at (7.5,-4.5) {$4'^{*}$};
\draw[black!50,line width=0.5pt] (0,0) grid[xstep=1,ystep=1] (8,-9);
\draw[line width=0.9pt] (0,0) rectangle (8,-9) (4,0) -- (4,-9) (6,0) -- (6,-9) (0,-4) -- (8,-4) (0,-8) -- (8,-8);
\node[font=\footnotesize] at (0.5,-8.5) {$\lambda^\vee$};
\node[font=\footnotesize] at (1.5,-8.5) {$|\lambda|$};
\node[font=\footnotesize] at (2.5,-8.5) {$|\lambda|$};
\node[font=\footnotesize] at (3.5,-8.5) {$-|\lambda|$};
\node[above] at (0.5,0.02) {$V$};
\node[above] at (1.5,0.02) {$D$};
\node[above] at (2.5,0.02) {$S$};
\node[above] at (3.5,0.02) {$S'$};
\node[above] at (4.5,0.02) {$z_1$};
\node[above] at (5.5,0.02) {$z_2$};
\node[above] at (6.5,0.02) {$z'_1$};
\node[above] at (7.5,0.02) {$z'_2$};
\draw[decorate,decoration={brace,amplitude=4pt}] (-0.12,-4) -- (-0.12,0) node[midway,left=5pt]{$V$};
\draw[decorate,decoration={brace,amplitude=4pt}] (-0.12,-8) -- (-0.12,-4) node[midway,left=5pt]{$V^*$};
\node[left] at (-0.06,-8.5) {$E_*$};
\end{tikzpicture}
\caption{The interaction grid of Theorem~\ref{mix:thm:main} for $M=V\oplus V^*$ and highest weight $\lambda$, shown before the auxiliary grading columns are added. There is one marker cycle for each summand, with its own rows and marker columns; the columns $V,D,S,S'$ are common to both. Cells $j,j^*$ (respectively $j',j'^*$) form one interaction, and the last row carries the dual of the prescribed weight.}
\label{fig:bigrid}
\end{figure}

Let $A$ be the direct sum of the row spaces and $B$ the direct sum of the column spaces constructed in Section~\ref{mix:sec:cycles}. For each selected interaction sector write $Y_c\oplus Z_c$, with $Y_c=E_j\otimes B_{p_j}$, $Z_c=E_{j+1}\otimes B_{q_j}$, and put $q_c=\dim Z_c$. Prescribe the rectangular Schur factor
\[
 \Sch_{(b(\xi)^{q_c})}(Y_c\oplus Z_c).
\]
Remove its twist $(\det Z_c)^{b(\xi)}$ using Lemma~\ref{mix:lem:reservoir}.

The extra row $E_*$ serves a different purpose (Figure~\ref{fig:bigrid}). In its cell $E_*\otimes B_j$ prescribe the rational Schur module of weight $\widetilde\lambda_{B_j}(\xi)^\vee$, where $\widetilde\lambda(\xi)$ is the weight list of \eqref{mix:eq:shweights} obtained from $j(\xi)$. The marker columns have zero weight, so their factors are trivial. On all other sectors prescribe the zero label. The sum of the weights in the extra row is zero by \eqref{mix:eq:balance}, so its general linear group acts trivially on the tensor product of its prescribed rational factors. The same two identities imply that the total column scalar weight and the column cocharacter weight contributed by these dual Schur modules are zero. The interaction factors after removal of their twists have total row and column scalar weights zero; each has cocharacter weight zero by the selected equal-cell condition.

Now choose positive decreasing constants $K_c$, one for every sector, with sufficiently large gaps, and add the shifts $K_c\ell(\xi)$ as in \eqref{mix:eq:padding}. The concatenated Schur labels give a polynomial partition $\gamma_0(\xi)$, linear in $\xi$. The signed entries of the dual Schur labels cause no problem, since all entries are linear and bounded on the compact section $\ell=1$. Combining the global padding and the reservoir twists gives a character of the product of all row and column groups,
\begin{equation}\label{mix:eq:character}
 \chi(\xi)=\prod_c(\det E_c^{\rm sec})^{K_c\ell(\xi)}
             \prod_{c\,\text{selected}}(\det Z_c)^{b(\xi)},
\end{equation}
where $E_c^{\rm sec}$ is the entire cell sector (not a row space). This character depends on $\xi$ only through $\ell(\xi)$. Write its row and column exponents as constant blocks and concatenate in the order of the row and column cocharacters to obtain $\ell(\xi)P_0$ and $\ell(\xi)Q_0$.

We check that these labels are partitions. For the padding part alone, the exponent at a row of weight $a_i$ is $\sum_j\dim(B_j)K(a_i+b_j)$, where $K(w):=K_c$ for the sector $c$ of weight $w$. Thus $K(w)$ is strictly increasing in $w$. Hence these exponents strictly increase with $a_i$; the analogous column statement follows by interchanging rows and columns. By first choosing gaps for the Schur labels and then multiplying every padding constant by a common sufficiently large integer, the padding differences dominate the fixed reservoir corrections. All row and column exponents are positive. Thus $P_0,Q_0$ are fixed polynomial partitions. Scalar degree balance, or the action of the scalar matrices on the maximal face, gives
\begin{equation}\label{mix:eq:sizes}
 |\gamma_0(\xi)|=\ell(\xi)|P_0|=\ell(\xi)|Q_0|.
\end{equation}
In particular the common size is linear in $\ell(\xi)$, although the individual parts of $\gamma_0(\xi)$ carry all the original weight data.

\subsubsection{Taking invariants after removing the twists}
Lemma~\ref{lem:face} identifies the top cocharacter face of $\Sch_{\gamma_0(\xi)}(A\otimes B)$, after removing $\chi(\xi)$, with the product of the rectangular sections and the extra-row rational factors. Its row and column trivial-isotypic part is precisely the highest-weight space with labels $\ell(\xi)P_0,\ell(\xi)Q_0$ in the original module. To justify this, the residual highest-weight labels are zero on each general linear block, which requires the trivial representation. Their combined cocharacter weight is zero by the construction and \eqref{mix:eq:balance}. Thus the specified weight lies on the top face (whether or not the desired space is nonzero), and all raising operators between distinct blocks vanish there. Conversely a vector of this prescribed weight in the full Schur module must lie in that face. This gives the asserted identification, not merely an injection.

Dehomogenize the reservoirs and momentarily allow the full polynomial algebras of the interactions. Take invariants under the original row groups. Lemma~\ref{mix:lem:contraction} produces exactly $\Sym(M)$ with the one-dimensional twists \eqref{mix:eq:shadow}. Taking the remaining column invariants against the extra-row factors extracts the prescribed highest weights. More precisely, for a rational $\GL(B_j)$-module $V$,
\[
 (V\otimes\Sch_{\lambda^\vee} B_j)^{\GL(B_j)}
 \cong\operatorname{Hom}_{\GL(B_j)}(\Sch_\lambda B_j,V)
 \cong V^{U_{B_j}}_\lambda .
\]
For the last map evaluate at a chosen highest-weight vector. Complete reducibility of rational representations of each general linear group identifies the invariant space with the indicated multiplicity space; the evaluation map is an isomorphism onto the whole highest-weight space, not just a map into it. The shadow and marker character conditions are automatic by \eqref{mix:eq:shweights}. The source is therefore exactly $R_\xi$. In each contributing fine degree every edge degree is at most $b(\xi)$ by \eqref{mix:eq:capacity}, so each reservoir contains the full required polynomial degree. Under the injective chart maps, the invariant space of the reservoirs is thus a subspace of the full interaction invariant space $R_\xi$ that contains every fine component of $R_\xi$. The two spaces coincide, even at a support hole. This uses containment of low-degree polynomials, not equality of the reservoir image with a degree truncation. We have proved
\begin{equation}\label{mix:eq:unrect}
 R_\xi\cong\HW_{\ell(\xi)P_0,\ell(\xi)Q_0}
 \Sch_{\gamma_0(\xi)}(A\otimes B).
\end{equation}

\subsubsection{Products and injectivity}
Contractions are maps of polynomial algebras; dehomogenization is multiplicative in the rectangular section degree; every determinant shift is linear in the original degree. The highest-weight extraction by dual Schur factors is compatible with the Cartan product on the dual factors: choose the embedding $\Sch_{\lambda+\mu}B\hookrightarrow\Sch_\lambda B\otimes\Sch_\mu B$ carrying the chosen highest-weight vector to the product highest-weight vector. The dual projection is the Cartan product. To fix scalars, note that the highest-weight vector $w_{\lambda^\vee}$ of $\Sch_{\lambda^\vee}B$ pairs nontrivially only with the lowest-weight vector $v_\lambda^{\rm low}$ of $\Sch_\lambda B$, and the embedding sends $v_{\lambda+\mu}^{\rm low}$ to $v_\lambda^{\rm low}\otimes v_\mu^{\rm low}$ by equivariance; normalizing $\langle w_{\lambda^\vee},v_\lambda^{\rm low}\rangle=1$ for all $\lambda$ makes the dual of the embedding equal the normalized Cartan product of Lemma~\ref{lem:face}(iii). For equivariant maps $f:\Sch_\lambda B\to V$ and $g:\Sch_\mu B\to V$ in the source algebra, their product is the composite of this embedding, $f\otimes g$, and multiplication in $V$. Evaluation on the chosen highest-weight vector therefore gives $f(v_\lambda)g(v_\mu)$. These choices are associative, by the compatible fundamental highest-weight vectors in the rational Cartan algebra. Finally the Schur-face identifications respect products by Lemma~\ref{lem:face}. Hence \eqref{mix:eq:unrect} assembles into a graded algebra isomorphism.

The label map is injective: its common size determines $\ell(\xi)$ by \eqref{mix:eq:sizes}; the fixed consecutive sector blocks of $\gamma_0(\xi)$ then recover the rational Schur weights on the extra row by subtracting the known padding. Dualizing recovers every original highest weight and torus character, hence $j(\xi)$ and $\xi$. This proves the fixed-two-shape assertion before imposing the rectangular restriction.

\subsection{A square among the fixed shapes}\label{mix:sec:square}
We now absorb one varying label into a rectangle, compatibly with the degree.

\begin{lemma}[Rectangular absorption]\label{mix:lem:absorb}
Let $(\alpha,\beta,\gamma)$ be a triple of partitions of common size $n$. Choose positive integers $r,q$ bounding the lengths of $\beta,\gamma$ respectively, and choose $K\geq\max(\alpha_1,\beta_1,\gamma_1)$ with $qK\geq n$. Define, with zero padding to the indicated lengths,
\begin{align*}
 \widehat\alpha&=((r+1)K-\gamma_q,\ldots,(r+1)K-\gamma_1,\alpha),\\
 \widehat\beta&=(qK+\beta_1,\ldots,qK+\beta_r,qK-n),\\
 \widehat\gamma&=(K^{q(r+1)}).
\end{align*}
These are partitions of equal size and $g(\widehat\alpha,\widehat\beta,\widehat\gamma)=g(\alpha,\beta,\gamma)$. For integral linear families of labels and $K$, with fixed ranks and these inequalities throughout a degree cone, this equality is induced by a graded algebra isomorphism.
\end{lemma}
\begin{proof}
Choose spaces $A_0,B_0,C_0$ with $\dim B_0=r$, $\dim C_0=q$, and $A_0$ sufficiently large. In $(C_0\oplus A_0)\otimes(B_0\oplus\C)$ assign cocharacter weights $(1,0)$ to both block decompositions. The highest sector $C_0\otimes B_0$ has dimension $qr$. The middle sector is $(A_0\otimes B_0)\oplus C_0$. The maximal face of the Schur module with rectangular label $(K^{qr+q})$ is
\[
 (\det(C_0\otimes B_0))^K\otimes
 \Sch_{(K^q)}((A_0\otimes B_0)\oplus C_0).
\]
In the second summand of the middle sector $C_0$ is tensored with the additional line of the second group. Remove its determinant twist and the determinant of the highest sector. Lemma~\ref{mix:lem:reservoir} gives polynomial functions in the representation $A_0\otimes B_0\otimes C_0^*$ with the inverse character of that line. The residual weights prescribed by the displayed partitions are $\alpha,\beta,\gamma^\vee$, and line weight $-n$. The line weight forces degree $n$. The Cauchy description in Lemma~\ref{mix:lem:reservoir} includes the full summand $\Sch_\gamma(A_0\otimes B_0)\otimes\Sch_\gamma C_0^*$, because $\gamma\subseteq(K^q)$; the specified $C_0$-highest weight selects exactly this summand. The prescribed weights have the maximal cocharacter value, and highest-weight extraction on this face gives the original Kronecker multiplicity by Cauchy and duality. All operations respect Cartan products and determinant characters as in Section~\ref{mix:sec:mainproof}; dualizing the third label here means highest-weight extraction for the contragredient action on $C_0^*$, equivalently a change of Borel in that factor. This is compatible with multiplication. Dominance follows from $(r+1)K-\gamma_1\geq rK\geq\alpha_1$ and $qK-n\geq0$; size equality follows by summing the parts.
\end{proof}

To finish Theorem~\ref{mix:thm:main}, use the symmetry of the triple tensor highest-weight algebra under permutation of its three factors and apply Lemma~\ref{mix:lem:absorb} to
\[
 (\alpha,\beta,\gamma)=(\gamma_0(\xi),\ell(\xi)Q_0,\ell(\xi)P_0).
\]
Choose $q,r$ large enough that $h=q(r+1)\geq |P_0|$, and set $K=h\ell(\xi)$. The common size of the input is $|P_0|\ell(\xi)\leq K$. The new rectangular label is $\ell(\xi)(h^h)$, the new second label is fixed up to $\ell(\xi)$, and only the remaining label varies with the original degree. Permute the three factors to put the rectangle first. The result is \eqref{mix:eq:main} with $P=(h^h)$. Injectivity is preserved because the new rectangle determines $\ell(\xi)$ and the appended block of $\widehat\alpha$ recovers $\gamma_0(\xi)$. This finishes the proof.

\begin{remark}
The use of the extra row is important: placing the dual Schur factors on distinct auxiliary rows would generally introduce different degree-dependent row characters. A single line row makes their total character zero by \eqref{mix:eq:balance}, so the two fixed shapes survive. The final construction uses neither a localization of the target graded algebra nor a limit of increasing auxiliary dimensions. Rectangular dehomogenization is an injective chart computation whose bounded image contains each full required component.
\end{remark}

\section{Consequences of the algebra realization}\label{mix:sec:consequences}
\begin{corollary}\label{mix:cor:cubic}
Every algebra covered by Theorem~\ref{mix:thm:main} has a multiplicative realization in rectangular-outer quadratic and cubic Schur plethysm, with one integral linear encoding of the degree. In the singly graded case, for $b=2,3$ there are a rectangle $\kappa_b$ and a partition $\Lambda_b$ with
\[
 \dim R_t=\ip{s_{t\Lambda_b}}{s_{t\kappa_b}[h_b]}\qquad(t\ge0).
\]
\end{corollary}
\begin{proof}
Compose Theorem~\ref{mix:thm:main} with the simultaneous realizations of Proposition~\ref{mix:prop:cubic} and Theorem~\ref{thm:gradedquad}. The rectangular widths are $|P|\ell(\xi)$.
\end{proof}

For fixed $k\ge2$ and spaces $V_1,\ldots,V_k$, put
\[
 \B_k=\Sym(V_1\otimes\cdots\otimes V_k)^{\prod_i U_{V_i}}.
\]
It is graded by $k$-tuples of partitions of the same size. By Schur--Weyl duality its dimension in the component $(\lambda_1,\ldots,\lambda_k)$ of size $n$ is the higher Kronecker coefficient
\[
 g_k(\lambda_1,\ldots,\lambda_k)=\dim([\lambda_1]\otimes\cdots\otimes[\lambda_k])^{S_n}.
\]
The size $n$ is a positive linear functional on the cone of tuples of dominant polynomial weights of equal size. Therefore Theorem~\ref{mix:thm:main} gives the following simultaneous identity, for all tuples with the prescribed length bounds.
\begin{corollary}\label{mix:cor:higher}
For every fixed $k$ and fixed dimensions of the $V_i$, there exist a square $P$, a partition $Q$ and an injective integral linear encoding of the degree into triples $(nP,nQ,\Gamma(\lambda_1,\ldots,\lambda_k))$ such that
\[
 g_k(\lambda_1,\ldots,\lambda_k)=g(nP,nQ,\Gamma(\lambda_1,\ldots,\lambda_k)).
\]
The identities arise from a multigraded algebra isomorphism between $\B_k$ and a slice of one ordinary Kronecker branching algebra.
\end{corollary}
The ranks in the target depend on the input ranks and tensor order; no uniform polynomial bound in growing tensor order is asserted.

The Newell--Littlewood realization also has a multiplicative form: take $M=(A\otimes B)\oplus(A\otimes C)\oplus(B\otimes C)$. Three Cauchy decompositions show that the $(\alpha,\beta,\gamma)$ highest-weight component has dimension $N_{\alpha,\beta,\gamma}$. Theorem~\ref{mix:thm:main} thus realizes this entire highest-weight algebra for fixed ranks, including parity-sensitive stretching rays, in one ordinary Kronecker algebra. Likewise any finitely generated submonoid of a lattice with pointed cone has a multigraded realization as a degree support: grade a polynomial ring by its nonzero monoid generators and apply the theorem with the corresponding torus grading.

Other examples follow directly. For a quiver with spaces $V_i$, take $M=\bigoplus_{a:i\to j}V_j\otimes V_i^*$ (or its dual for the coordinate ring). Semi-invariants are the $\prod_i\SL(V_i)$-invariants, with the central characters recorded by determinant weights. Thus all positively graded character slices, including compatible arrow gradings, have Kronecker realizations. Taking $M=\operatorname{End}(\C^d)^{\oplus m}$ gives the simultaneous matrix trace algebra with its polynomial or matrix multigrading.

For the mixed tensor invariant ring in \eqref{mix:eq:fft}, taking $\dim D=p$, $\dim F=q$, $\dim E=r\le\min(p,q)$ gives $\Sym(D\otimes F)/I_{r+1}$ by the fundamental theorems of invariant theory. Give the contractions degree one (assign degrees one and zero to the two summands). This makes every determinantal coordinate ring a Kronecker stretching algebra. For instance the singular $3\times3$ matrix hypersurface has Hilbert series $(1-z^3)/(1-z)^9$, realized with its determinant relation.

In the scalar case, after an integral translation of a rational polytope $P$ into the nonnegative orthant, clearing denominators and adjoining slack variables identifies $S_P=\{(t,x):t\ge0,\ x\in tP\cap\Z^d\}$ with the nonnegative integral kernel of an integer matrix, retaining $t$. Its semigroup algebra is a torus-invariant polynomial algebra and hence is already covered by Theorem~\ref{mix:thm:main}. The following direct realization gives explicit quantitative and shape control.

\section{Scalar cycles and Ehrhart algebras}\label{sec:poly}
The existence of an Ehrhart-algebra realization follows already from the mixed tensor theorem. That proof, however, uses auxiliary spaces whose dimensions are bounded by products of tensor dimensions and an abstract capacity bound. For questions about the sizes or the shapes of the resulting partitions, a more direct construction is useful.

When all row and column spaces are lines, the symmetric powers of a weight sector have a monomial basis. Their weights are just row, column and color sums of a matrix of exponents. Thus the realization problem becomes one of encoding arbitrary bounded systems of integral linear equations by these three kinds of sums. We first explain the conversion from matrices to Schur faces, and then construct the required matrices. De Loera and Onn's transportation realization of linear and integer programs \cite{DLO} is a precedent for this encoding problem; here all colors must come from one additive cocharacter. Transportation methods also enter Kronecker stability \cite{Stembridge} and bounds on Kronecker coefficients \cite{PakPanovaCT}. The question of a lattice-counting description of general multiplicities is distinct: obstructions to such descriptions are known for plethysm \cite{KM}. We instead start with a given lattice-point algebra and construct its representation-theoretic host.

\subsection{Colored matrices}
Let $a_1>\cdots>a_R$ and $b_1>\cdots>b_C$ be integer weights, and call $a_i+b_j$ the color of cell $(i,j)$. Write $s$ for the number of colors and $Y_\ell$ ($1\le\ell\le s$) for the span of all cells at the $\ell$th color in decreasing order, of dimension $d_\ell$. Prescribe nonnegative integral row, column and color margins $u_i,v_j,m_\ell$. Assume the identities
\begin{equation}\label{eq:balance}
 \sum_i u_i=\sum_jv_j=\sum_\ell m_\ell,\qquad
 \sum_i a_i u_i+\sum_j b_j v_j=\sum_\ell c_\ell m_\ell,
\end{equation}
where $c_\ell$ denotes the color. A sufficient condition is a real feasible matrix. The identities, however, also allow infeasible systems.
\begin{lemma}[Colored-matrix realization]\label{lem:colored}
There exist partitions $\alpha,\beta,\gamma$ such that $\mathcal K_{\alpha,\beta,\gamma}$ has a monomial basis indexed in degree $t$ by nonnegative integral matrices with row, column and color margins $tu,tv,tm$. The product adds matrices and degrees.
\end{lemma}
\begin{proof}
Take $A=\C^R,B=\C^C$ with these cocharacters. Choose nonnegative shifts $K_\ell$ such that the blocks $(K_\ell+m_\ell,K_\ell^{d_\ell-1})$ concatenate to a partition $\gamma$. Set
\[
 \alpha_i=u_i+\sum_j K_{\operatorname{lev}(i,j)},\qquad
 \beta_j=v_j+\sum_i K_{\operatorname{lev}(i,j)}.
\]
Choose $K_\ell=K_{\ell+1}+m_{\ell+1}+B_0$ (with $K_s=0$), where $B_0$ exceeds every $u_i,v_j$. The decrease in row and column weights then ensures dominance. When all row margins and all column margins are constant separately, one may take $B_0=0$. The first identity of \eqref{eq:balance} gives equality of partition sizes, and the second gives equality with the maximal cocharacter weight. By Lemma~\ref{lem:face}, after removing the determinant character the top face is $\bigotimes_\ell\Sym^{tm_\ell}Y_\ell$. Its monomial weight basis at the target consists of exactly the prescribed matrices. All positive-root operators of $\GL(A)\times\GL(B)$ strictly increase cocharacter weight and hence vanish there. The multiplicative assertion of Lemma~\ref{lem:face} gives ordinary multiplication of these monomials, with determinant twists adding in $t$.
\end{proof}

\subsection{Arithmetic cycles}\label{sec:arithmetic-cycle}
A color margin can impose a linear equation provided that all copies of a variable appearing in it are tied together. The simplest way to transmit a scalar exponent is to give every vertex of an even cycle the same margin. Once one edge exponent is known, the remaining exponents alternate between that value and its complement. To impose signed linear equations, we assign colors to these two classes of edges. As in the mixed tensor proof, private markers make the specified colors additive and exclude unwanted cells. The following theorem implements this idea at all dilation degrees at once.

\begin{theorem}[Ehrhart algebra realization]\label{thm:poly}
For every nonempty rational polytope $P\subset\mathbb R^d$, there are explicitly constructible partitions $\alpha,\beta,\gamma$ such that
\begin{equation}\label{eq:ehrhart}
 \mathcal K_{\alpha,\beta,\gamma}\cong\C[S_P],\qquad
 S_P=\{(t,x):t\in\mathbb Z_{\ge0},\ x\in tP\cap\mathbb Z^d\},
\end{equation}
with the grading given by $t$. In particular $g(t\alpha,t\beta,t\gamma)=|tP\cap\mathbb Z^d|$ for every $t\ge0$ (with $0P=\{0\}$).
\end{theorem}
Figure~\ref{fig:ehrhart} shows the statement for a rational triangle.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,x=0.66cm,y=0.66cm]
\begin{scope}[shift={(0.00,0)}]
\filldraw[fill=black!12,line width=0.8pt,line join=round] (0,0) -- (1.50,0) -- (0.50,1) -- cycle;
\fill (0,0) circle (1.7pt);
\fill[black!45] (0,1) circle (0.9pt);
\fill (1,0) circle (1.7pt);
\fill[black!45] (1,1) circle (0.9pt);
\fill[black!45] (2,0) circle (0.9pt);
\fill[black!45] (2,1) circle (0.9pt);
\node[below] at (1.00,-0.35) {$P$};
\node[below,font=\footnotesize] at (1.00,-1.05) {$2$};
\end{scope}
\begin{scope}[shift={(3.50,0)}]
\filldraw[fill=black!12,line width=0.8pt,line join=round] (0,0) -- (3.00,0) -- (1.00,2) -- cycle;
\fill (0,0) circle (1.7pt);
\fill[black!45] (0,1) circle (0.9pt);
\fill[black!45] (0,2) circle (0.9pt);
\fill (1,0) circle (1.7pt);
\fill (1,1) circle (1.7pt);
\fill (1,2) circle (1.7pt);
\fill (2,0) circle (1.7pt);
\fill (2,1) circle (1.7pt);
\fill[black!45] (2,2) circle (0.9pt);
\fill (3,0) circle (1.7pt);
\fill[black!45] (3,1) circle (0.9pt);
\fill[black!45] (3,2) circle (0.9pt);
\node[below] at (1.50,-0.35) {$2P$};
\node[below,font=\footnotesize] at (1.50,-1.05) {$7$};
\end{scope}
\begin{scope}[shift={(8.00,0)}]
\filldraw[fill=black!12,line width=0.8pt,line join=round] (0,0) -- (4.50,0) -- (1.50,3) -- cycle;
\fill (0,0) circle (1.7pt);
\fill[black!45] (0,1) circle (0.9pt);
\fill[black!45] (0,2) circle (0.9pt);
\fill[black!45] (0,3) circle (0.9pt);
\fill (1,0) circle (1.7pt);
\fill (1,1) circle (1.7pt);
\fill (1,2) circle (1.7pt);
\fill[black!45] (1,3) circle (0.9pt);
\fill (2,0) circle (1.7pt);
\fill (2,1) circle (1.7pt);
\fill (2,2) circle (1.7pt);
\fill[black!45] (2,3) circle (0.9pt);
\fill (3,0) circle (1.7pt);
\fill (3,1) circle (1.7pt);
\fill[black!45] (3,2) circle (0.9pt);
\fill[black!45] (3,3) circle (0.9pt);
\fill (4,0) circle (1.7pt);
\fill[black!45] (4,1) circle (0.9pt);
\fill[black!45] (4,2) circle (0.9pt);
\fill[black!45] (4,3) circle (0.9pt);
\fill[black!45] (5,0) circle (0.9pt);
\fill[black!45] (5,1) circle (0.9pt);
\fill[black!45] (5,2) circle (0.9pt);
\fill[black!45] (5,3) circle (0.9pt);
\node[below] at (2.50,-0.35) {$3P$};
\node[below,font=\footnotesize] at (2.50,-1.05) {$10$};
\end{scope}
\begin{scope}[shift={(14.50,0)}]
\filldraw[fill=black!12,line width=0.8pt,line join=round] (0,0) -- (6.00,0) -- (2.00,4) -- cycle;
\fill (0,0) circle (1.7pt);
\fill[black!45] (0,1) circle (0.9pt);
\fill[black!45] (0,2) circle (0.9pt);
\fill[black!45] (0,3) circle (0.9pt);
\fill[black!45] (0,4) circle (0.9pt);
\fill (1,0) circle (1.7pt);
\fill (1,1) circle (1.7pt);
\fill (1,2) circle (1.7pt);
\fill[black!45] (1,3) circle (0.9pt);
\fill[black!45] (1,4) circle (0.9pt);
\fill (2,0) circle (1.7pt);
\fill (2,1) circle (1.7pt);
\fill (2,2) circle (1.7pt);
\fill (2,3) circle (1.7pt);
\fill (2,4) circle (1.7pt);
\fill (3,0) circle (1.7pt);
\fill (3,1) circle (1.7pt);
\fill (3,2) circle (1.7pt);
\fill (3,3) circle (1.7pt);
\fill[black!45] (3,4) circle (0.9pt);
\fill (4,0) circle (1.7pt);
\fill (4,1) circle (1.7pt);
\fill (4,2) circle (1.7pt);
\fill[black!45] (4,3) circle (0.9pt);
\fill[black!45] (4,4) circle (0.9pt);
\fill (5,0) circle (1.7pt);
\fill (5,1) circle (1.7pt);
\fill[black!45] (5,2) circle (0.9pt);
\fill[black!45] (5,3) circle (0.9pt);
\fill[black!45] (5,4) circle (0.9pt);
\fill (6,0) circle (1.7pt);
\fill[black!45] (6,1) circle (0.9pt);
\fill[black!45] (6,2) circle (0.9pt);
\fill[black!45] (6,3) circle (0.9pt);
\fill[black!45] (6,4) circle (0.9pt);
\node[below] at (3.00,-0.35) {$4P$};
\node[below,font=\footnotesize] at (3.00,-1.05) {$19$};
\end{scope}
\end{tikzpicture}
\caption{Theorem~\ref{thm:poly} for the triangle $P$ with vertices $(0,0)$, $(\tfrac32,0)$, $(\tfrac12,1)$. The numbers $|tP\cap\Z^2|=g(t\alpha,t\beta,t\gamma)$ are $1,2,7,10,19,24,37,44,61,\ldots$ for $t=0,1,2,\ldots$, equal to $\tfrac14(3t^2+6t+4)$ for even $t$ and $\tfrac14(3t^2+4t+1)$ for odd $t$.}
\label{fig:ehrhart}
\end{figure}

\begin{proof}
Translate $P$ by an integral vector so its coordinates are nonnegative, and write it using integral inequalities $Ax\le b$ (clear denominators in the inequalities, not in the lattice). Introduce the slack vector $y=b-Ax$. Compactness gives a common positive integral upper bound $M$ on the translated coordinates and slacks. At degree $t$ the slack vector is $tb-Ax$, and the translation is multiplied by $t$. Thus the resulting system, which we denote by $Hx=tb$, $0\le x_j\le Mt$, is in additive, degree-preserving bijection with $S_P$. We may enlarge the system by complement variables $x_j+y_j=Mt$ (at degree $t$) to ensure nonzero columns; we may add a fixed-zero variable for a zero-dimensional empty system. Append the negative sum of the rows as a redundant equation. Each column now sums to zero. Let $r_j=2\sum_{h_{ij}>0}h_{ij}=2\sum_{h_{ij}<0}|h_{ij}|$, a positive even integer.

Introduce independent formal colors $e_i$ and put $c_i=e_i,d_i=-e_i$. For column $j$ form two lists $P_j,Q_j$ of length $r_j$: $P_j$ contains $h_{ij}$ copies of each of $c_i,d_i$ for $h_{ij}>0$, and $Q_j$ contains $|h_{ij}|$ copies of each for $h_{ij}<0$. Their color supports are disjoint and both lists sum to zero. With $r=r_j$ and private independent markers $z_1,\ldots,z_r$, form the alternating edge lists of a bipartite cycle of length $4r$:
\[
 A=(z_1,\ldots,z_r,P_j),\qquad B=(Q_j,z_1,\ldots,z_r).
\]
Write $R_i,C_i$ for the row and column vertices. The edges are $(R_i,C_i)$ of color $A_i$ and $(R_{i+1},C_i)$ of color $B_i$, with cyclic indices. Every vertex has margin $Mt$. The edge exponents alternate between $x_j$ on $A$-edges and $Mt-x_j$ on $B$-edges: at each vertex the second incident exponent is uniquely determined by the first. Figure~\ref{fig:scalar} gives the smallest example, corresponding to a column with entries $1,-1$. Each marker has margin $Mt$; the contribution to each of $c_i,d_i$ is $h_{ij}x_j+Mt\max(-h_{ij},0)$. Prescribe for these two colors the common margin $t(b_i+M\sum_j\max(-h_{ij},0))$, nonnegative by feasibility of $P$. This enforces exactly $Hx=tb$. All auxiliary exponents are determined uniquely and add under multiplication.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,
  rv/.style={circle,fill=black,minimum size=0.17cm,inner sep=0pt},
  cv/.style={circle,draw,fill=white,line width=0.6pt,minimum size=0.17cm,inner sep=0pt},
  ae/.style={line width=0.9pt},
  be/.style={line width=0.9pt,densely dashed}]
\begin{scope}
\foreach \n/\k in {R1/0,C1/1,R2/2,C2/3,R3/4,C3/5,R4/6,C4/7}{\coordinate (\n) at ({112.5-45*\k}:1.95);}
\draw[ae] (R1) -- (C1) (R2) -- (C2) (R3) -- (C3) (R4) -- (C4);
\draw[be] (C1) -- (R2) (C2) -- (R3) (C3) -- (R4) (C4) -- (R1);
\foreach \k/\t in {0/$z_1$,1/$e_2$,2/$z_2$,3/$-e_2$,4/$e_1$,5/$z_1$,6/$-e_1$,7/$z_2$} {\node[font=\footnotesize] at ({90-45*\k}:1.43) {\t};}
\foreach \k in {1,...,4} {\node[rv] at (R\k) {}; \node[cv] at (C\k) {};}
\foreach \n/\k/\t in {R1/0/$R_1$,C1/1/$C_1$,R2/2/$R_2$,C2/3/$C_2$,R3/4/$R_3$,C3/5/$C_3$,R4/6/$R_4$,C4/7/$C_4$} {\node at ({112.5-45*\k}:2.32) {\t};}
\end{scope}
\begin{scope}[xshift=4.9cm,yshift=1.75cm,x=1.35cm,y=0.87cm]
\newcommand{\cellat}[4]{\filldraw[fill=#3,line width=0.5pt] (#2-1,-#1) rectangle (#2,-#1+1); \node at (#2-0.5,-#1+0.5) {#4};}
\draw[line width=0.5pt] (0,0) grid[xstep=1,ystep=1] (4,-4);
\cellat{1}{1}{black!16}{$z_1$}\cellat{2}{2}{black!16}{$z_2$}\cellat{3}{3}{black!16}{$e_1$}\cellat{4}{4}{black!16}{$-e_1$}
\cellat{2}{1}{white}{$e_2$}\cellat{3}{2}{white}{$-e_2$}\cellat{4}{3}{white}{$z_1$}\cellat{1}{4}{white}{$z_2$}
\foreach \c in {1,...,4} {\node[above] at (\c-0.5,0.02) {$C_\c$}; \node[left] at (-0.03,-\c+0.5) {$R_\c$};}
\end{scope}
\end{tikzpicture}
\caption{The cycle of Theorem~\ref{thm:poly} for a column $(1,-1)^{\mathsf T}$ of $H$, and the same cycle as a colored matrix. Solid edges and shaded cells carry the exponent $x_j$; dashed edges and the other marked cells carry $Mt-x_j$. Both occurrences of a marker $z_i$ together have margin $Mt$.}
\label{fig:scalar}
\end{figure}

It remains to realize the selected colors as sums of vertex weights, with no extra cells. Within each cycle give the vertices formal weights $\rho_i,\chi_i$ by setting $\rho_1=0$, $\chi_i=A_i-\rho_i$ and $\rho_{i+1}=\rho_i+B_i-A_i$. Equality of the two list sums closes the cycle. Along any path from a row to a column, alternating the signs of the edge colors starting with a plus telescopes to the sum of the endpoint weights. For a nonedge $(R_i,C_k)$ of weight $\rho_i+\chi_k$, a shortest path has odd length between $3$ and $2r-1$. The two occurrences of $z_i$ are at positions $2i-1$ and $2r+2i$ in the cyclic edge list $A_1,B_1,\ldots,A_{2r},B_{2r}$. Their smaller cyclic distance is $2r-1$, so a path with at most $2r-1$ edges cannot contain both occurrences. The only adjacent pair of nonmarker edges is $B_r,A_{r+1}$, at the transition between the two halves of the lists. A path of length at least five therefore contains at least two independent markers, and cannot give a selected color. For length three, if there is just one marker, it either occurs with sign $-1$ in the middle, or the other two edges contribute a nonzero difference of colors from the disjoint supports of $P_j,Q_j$. In neither case is the sum selected. Every path of length three contains a marker. Thus there are no extra selected cells.

Separate the cycles by adding an independent shift to the rows of each cycle and subtracting it from its columns. Every off-diagonal cell then has a nonzero shift coordinate, so is unselected. Distinct rows (or columns) have distinct weights: equality would give identical neighborhoods in the selected graph, a disjoint union of simple cycles of length at least eight, which has no such pair. Specialize the independent coordinates to powers of a sufficiently large integer to preserve the finite set of required equalities and inequalities. Order the rows and columns accordingly. Let $N=2\sum_jr_j$ be the number of rows and also columns. All row and column margins are $M$ at $t=1$; all unselected colors have margin zero. A rational point of $P$ provides a real feasible matrix, hence \eqref{eq:balance}. Lemma~\ref{lem:colored} gives the desired algebra because the bijection of lattice points and matrices respects addition.
\end{proof}

The qualitative realization did not require any estimate on the auxiliary spaces. Here the cycle size is controlled directly by the coefficients of the linear system. We record the resulting bound, since it lets us distinguish the size of a Kronecker label from the arithmetic complexity of its stretching support. With $N=2\sum_jr_j$, the sum of color margins is $NM$. The choice $K_\ell=\sum_{a>\ell}m_a$ in Lemma~\ref{lem:colored} gives $|\alpha|=|\beta|=|\gamma|\le M(N^3+N)$ and lengths at most $N^2$. The integer cocharacters can be encoded with polynomially many bits in $N$ and the coefficient list size: each formal difference has bounded integer coefficients, so radix specialization is explicit. No large cocharacter value enters the partition entries.

For fixed $H,M$ the cycles and row and column margins do not depend on the right-hand side $b$. Call $b$ admissible if its prescribed color margins are nonnegative, its entries sum to zero (including the redundant row), and $b_i=0$ for each zero row of $H$. Then \eqref{eq:balance} holds, even without feasibility. Choosing the shifts uniformly on a bounded set of admissible $b$ fixes $\alpha,\beta$ and makes $\gamma(b)$ affine in $b$. Increasing one original coordinate by one (with the compensating change in the redundant row) moves two boxes in $\gamma(b)$.

Fix $n\ge3$ and all three-literal clauses on three distinct variables. For a Boolean choice of active clauses $b_j$, use $x_i+\bar x_i=1$ and $L_{j,1}+L_{j,2}+L_{j,3}-s_j=b_j$ with $L_{j,i}$ the corresponding literal variable. All variables are bounded by $3$ and the slack $s_j$ is unique for each satisfying assignment. The affine construction gives a single tensor product $[\alpha]\otimes[\beta]$ of polynomial size in $n$ and an injective affine family $\gamma(b)$ whose Kronecker multiplicities count satisfying assignments for every subset of clauses. Each clause toggle moves two boxes: the margins of the two colors $c_j,d_j$ of the toggled equation each increase by one, and those of the redundant row each decrease by one. The same box contains a real solution for every choice of $b$: take $x_i=\bar x_i=1/2$ and $s_j=3/2-b_j$. Thus every augmented margin is admissible, including the redundant row; the uniform shifts have polynomial size because there are polynomially many cells and all margins are polynomially bounded. Applying Theorem~\ref{thm:main} to this family places the entire table in one symmetric cubic plethysm expansion. The two-box changes are preserved by the padded concatenation and conjugation.

\begin{corollary}[Every normal projective toric variety is a Kronecker quotient]\label{cor:toric}
Every normal projective toric variety occurs as $\operatorname{Proj}\mathcal K_{\alpha,\beta,\gamma}$ and as the projective spectrum of rectangular quadratic and cubic plethysm stretching algebras. Every positively graded normal affine semigroup algebra (in particular every positively graded polynomial ring) occurs as a Kronecker stretching algebra. The possible sets $\{t\ge0:g(t\alpha,t\beta,t\gamma)>0\}$ are exactly the additive submonoids of $\mathbb Z_{\ge0}$.
\end{corollary}
\begin{proof}
An ample torus-equivariant line bundle on a normal projective toric variety has section ring the Ehrhart algebra of its lattice polytope \cite{CLS}. Apply Theorems~\ref{thm:poly}, \ref{thm:gradedcubic}, and \ref{thm:gradedquad}. For a pointed rational cone $C\subset L_\mathbb R$ with a positive integral grading $\ell$, take $P=C\cap\{\ell=1\}$ in lattice coordinates: $x\mapsto(\ell(x),x)$ identifies $C\cap L$ with $S_P$ as graded semigroups. For a polynomial ring with at least one generator use the rational simplex $P=\{x\ge0:\sum_i a_i x_i=1\}$ for positive integral degrees $a_i$, so its semigroup algebra is $\C[X_1,\ldots,X_k]$ with $\deg X_i=a_i$. Every nonzero additive submonoid of $\mathbb Z_{\ge0}$ is finitely generated (take its least positive element and the least member of each occupied residue class modulo the least positive element), so occurs as the degree support of such a ring. The ring $\C$ and support $\{0\}$ are realized by $((2),(2),(1,1))$. Conversely the domain property of the Cartan algebra implies closure under addition, and degree zero contains the unit.
\end{proof}

Briand, Orellana and Rosas \cite{BOR} disproved the original saturation assertion by examples with few rows. The revised hypotheses in Mulmuley's appendix allow nonzero saturation and positivity indices, but require them to be polynomially bounded in the largest partition height. Derksen and Makam \cite{DM} establish exponential generator-degree lower bounds for tensor invariant rings. The size estimate above lets us test the index bounds directly on Kronecker rays.

\begin{corollary}[Superpolynomial saturation and positivity indices]\label{cor:gct}
For each $n\ge1$ there are triples of partitions of common size $O(n^3)$ and lengths $O(n^2)$ with
\begin{equation}\label{eq:hilbert}
 \sum_{t\ge0}g(t\alpha,t\beta,t\gamma)z^t=\frac{1}{(1-z^{2^n})(1-z^{2^n+1})}.
\end{equation}
Their saturation and positivity indices (in the sense of \cite[Appendix]{BOR}) are both $2^{2n}-2^n-1$. The minimal quasiperiod is $2^n(2^n+1)$, and the minimal homogeneous generator degrees are $2^n,2^n+1$. In every rational presentation with polynomial numerator and denominator of the form in \cite[Appendix, (5.1)]{BOR}, the largest denominator exponent is at least $2^n+1$. Thus the polynomial-height bounds of relaxed SH(a), PH2 and PH3 fail for Kronecker coefficients, even if height is replaced by unary input size.
\end{corollary}
\begin{proof}
Encode $2^n u+(2^n+1)v=1$ by two doubling chains $x_0=u,y_0=v$, $x_{i+1}=2x_i,y_{i+1}=2y_i$ for $0\le i<n$, and $x_n+y_n+y_0=1$. Every variable lies in $[0,1]$ and the absolute-entry sum of the augmented integer system is $O(n)$, hence the cycle construction uses $N=O(n)$ and $M=1$. It preserves the graded polynomial ring with generator degrees $L=2^n,L+1$. This gives \eqref{eq:hilbert} and the size bounds. Figure~\ref{fig:hilbert} shows the case $n=2$.

For coprime positive $a,b>1$, the number of solutions of $au+bv=t$ increases by one when $t$ increases by $ab$: choose the unique residue $v_0\in[0,a-1]$ with $bv_0\equiv t\pmod a$, then count $v=v_0+ka$ with $k\ge0$ and $bv\le t$. For $t$ in a fixed residue class modulo $ab$, let $u_0\in[0,b-1]$ and $v_0\in[0,a-1]$ be the least nonnegative solutions of $au_0\equiv t\pmod b$ and $bv_0\equiv t\pmod a$. Then the constituent polynomial is $1+(t-au_0-bv_0)/(ab)$. This follows by counting $u=u_0+bi$, $v=v_0+aj$ with $i+j=(t-au_0-bv_0)/(ab)$, which is at least $-1$ for $t\ge0$. Its root in that residue class is the last missing integer there (possibly negative). The largest root is $ab-a-b$, attained for $u_0=b-1$ and $v_0=a-1$. Thus shifting the quasipolynomial by $ab-a-b$ makes all constant terms nonnegative and all slopes positive, and every smaller nonnegative integral shift leaves a positive integer root in a nonzero constituent. The saturation index (positivity at positive integers of each nonzero constituent after shifting) and the positivity index (nonnegative coefficients after shifting) both equal $ab-a-b$. Take $a=L,b=L+1$. At a primitive $(L+1)$-th root of unity the series has a pole, so any expression with denominator $\prod_i(1-z^{a_i})^{d_i}$ must have at least one $a_i$ divisible by $L+1$. In particular its maximum is at least $L+1$, independently of the choice of positive form. This also obstructs the modular index, defined from the minimal positive form. Poles at primitive $a$-th and $b$-th roots force every quasiperiod to be divisible by both $a$ and $b$, hence by $ab$; the constituent formula gives equality. The algebra isomorphism with the weighted polynomial ring forces the two stated generator degrees, by its graded space of indecomposables. The density condition SH(b) is not addressed here. The preprint \cite{GCTcounter} obtains, by a different method, a modular-index obstruction for triple-rectangular Kronecker coefficients, which refutes PH3 for Kronecker coefficients, together with index obstructions for symmetric cubic plethysm. Its first version left SH(a) and PH2 for Kronecker coefficients open; its second version records the present corollary as settling them.
\end{proof}

Theorem~\ref{thm:gradedcubic} transports the same series to $\ip{s_{t\Lambda}}{s_{t\kappa}[h_3]}$ with $\kappa$ rectangular. Indeed, $|\kappa|=O(md^3)=O(n^9)$, where $m=O(n^3)$ and $d=O(n^2)$ bound the original size and lengths. The ambient groups have ranks $3d$ and $\binom{3d+2}{3}$, and the label heights are $O(d^3)$. All three polynomial index bounds therefore fail for these rectangular cubic rays as well, with the inner label fixed as in \cite[Sections 1.6, 3.3--3.4]{GCTVI}. Theorem~\ref{thm:gradedquad} transfers the same series and generator-degree obstruction to rectangular quadratic rays with polynomial overhead.

\paragraph{Rays without holes.} The large indices do not come from missing degrees. Put $a=2^n$ with $n\ge3$, and add one variable $w$ to the last equation in the proof of Corollary~\ref{cor:gct}, so that it reads $w+x_n+y_n+y_0=1$. The same construction, of common size $O(n^3)$, then realizes the weighted polynomial ring with generator degrees $1,a,a+1$; Theorem~\ref{thm:stairweights} realizes it with one staircase label. Hence $g(\alpha,\beta,\gamma)=1$, and for every $t\ge0$
\[
 g(t\alpha,t\beta,t\gamma)=F(t):=\#\{(u,v)\in\mathbb Z_{\ge0}^2:au+(a+1)v\le t\}\ge1 .
\]
Grouping the solutions by $k=u+v$, and writing $K_1=\lfloor t/(a+1)\rfloor$, $K_2=\lfloor t/a\rfloor$,
\[
 F(t)=\sum_{k=0}^{K_1}(k+1)+\sum_{k=K_1+1}^{K_2}(t-ak+1),
\]
since $\min(k,t-ak)$ equals $k$ exactly when $k\le K_1$. On the residue class $t\equiv-1\pmod a$, $t\equiv a/2+1\pmod{a+1}$, substituting $K_1=(t-a/2-1)/(a+1)$ and $K_2=(t-a+1)/a$ gives the constituent
\[
 \frac{t^2+2(a+1)t-\bigl(\tfrac{a^3}{4}-\tfrac{a^2}{2}-2a-1\bigr)}{2a(a+1)},
\]
whose larger root is $R=\tfrac a2\sqrt{a+2}-(a+1)$. It is increasing on $[0,\infty)$ and negative at $0$, so it is negative on $[0,R)$. A shift by $s$ leaves this constituent negative at the positive integer $1$ when $s+1<R$, and leaves its constant term negative when $s<R$. Therefore the saturation and positivity indices of this ray are at least $R-1>2^{3n/2-1}-2^n-2$, although every coefficient on the ray is positive.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=0.62cm,y=0.52cm,yshift=-0.1cm]
\filldraw[fill=black!16,line width=0.5pt] (0,0) rectangle (1,1); \node at (0.5,0.5) {$11$};
\filldraw[fill=black!16,line width=0.5pt] (0,1) rectangle (1,2); \node at (0.5,1.5) {$6$};
\filldraw[fill=black!16,line width=0.5pt] (0,2) rectangle (1,3); \node at (0.5,2.5) {$1$};
\filldraw[fill=black!16,line width=0.5pt] (1,0) rectangle (2,1); \node at (1.5,0.5) {$7$};
\filldraw[fill=black!16,line width=0.5pt] (1,1) rectangle (2,2); \node at (1.5,1.5) {$2$};
\filldraw[fill=black!16,line width=0.5pt] (2,0) rectangle (3,1); \node at (2.5,0.5) {$3$};
\draw[black!50,line width=0.5pt] (0,0) grid[xstep=1,ystep=1] (5,4);
\draw[line width=0.8pt] (0,0) rectangle (5,4);
\draw[densely dashed,line width=0.6pt] (0,4) -- (5,0);
\node[below=3pt] at (2.5,0) {$20-4i-5j$};
\end{scope}
\begin{scope}[xshift=4.4cm,x=0.335cm,y=0.72cm]
\draw[-{Stealth[length=1.8mm]},line width=0.6pt] (-0.7,0) -- (31.6,0) node[right]{$t$};
\draw[-{Stealth[length=1.8mm]},line width=0.6pt] (-0.7,0) -- (-0.7,2.9);
\draw[line width=0.6pt] (-0.85,1) -- (-0.55,1); \node[left,font=\footnotesize] at (-0.8,1) {$1$};
\draw[line width=0.6pt] (-0.85,2) -- (-0.55,2); \node[left,font=\footnotesize] at (-0.8,2) {$2$};
\draw[line width=0.8pt] (0,0) -- (0,1); \fill (0,1) circle (1.5pt);
\draw[fill=white,line width=0.6pt] (1,0) circle (1.5pt);
\draw[fill=white,line width=0.6pt] (2,0) circle (1.5pt);
\draw[fill=white,line width=0.6pt] (3,0) circle (1.5pt);
\draw[line width=0.8pt] (4,0) -- (4,1); \fill (4,1) circle (1.5pt);
\draw[line width=0.8pt] (5,0) -- (5,1); \fill (5,1) circle (1.5pt);
\draw[fill=white,line width=0.6pt] (6,0) circle (1.5pt);
\draw[fill=white,line width=0.6pt] (7,0) circle (1.5pt);
\draw[line width=0.8pt] (8,0) -- (8,1); \fill (8,1) circle (1.5pt);
\draw[line width=0.8pt] (9,0) -- (9,1); \fill (9,1) circle (1.5pt);
\draw[line width=0.8pt] (10,0) -- (10,1); \fill (10,1) circle (1.5pt);
\draw[fill=white,line width=0.6pt] (11,0) circle (1.5pt);
\draw[line width=0.8pt] (12,0) -- (12,1); \fill (12,1) circle (1.5pt);
\draw[line width=0.8pt] (13,0) -- (13,1); \fill (13,1) circle (1.5pt);
\draw[line width=0.8pt] (14,0) -- (14,1); \fill (14,1) circle (1.5pt);
\draw[line width=0.8pt] (15,0) -- (15,1); \fill (15,1) circle (1.5pt);
\draw[line width=0.8pt] (16,0) -- (16,1); \fill (16,1) circle (1.5pt);
\draw[line width=0.8pt] (17,0) -- (17,1); \fill (17,1) circle (1.5pt);
\draw[line width=0.8pt] (18,0) -- (18,1); \fill (18,1) circle (1.5pt);
\draw[line width=0.8pt] (19,0) -- (19,1); \fill (19,1) circle (1.5pt);
\draw[line width=0.8pt] (20,0) -- (20,2); \fill (20,2) circle (1.5pt);
\draw[line width=0.8pt] (21,0) -- (21,1); \fill (21,1) circle (1.5pt);
\draw[line width=0.8pt] (22,0) -- (22,1); \fill (22,1) circle (1.5pt);
\draw[line width=0.8pt] (23,0) -- (23,1); \fill (23,1) circle (1.5pt);
\draw[line width=0.8pt] (24,0) -- (24,2); \fill (24,2) circle (1.5pt);
\draw[line width=0.8pt] (25,0) -- (25,2); \fill (25,2) circle (1.5pt);
\draw[line width=0.8pt] (26,0) -- (26,1); \fill (26,1) circle (1.5pt);
\draw[line width=0.8pt] (27,0) -- (27,1); \fill (27,1) circle (1.5pt);
\draw[line width=0.8pt] (28,0) -- (28,2); \fill (28,2) circle (1.5pt);
\draw[line width=0.8pt] (29,0) -- (29,2); \fill (29,2) circle (1.5pt);
\draw[line width=0.8pt] (30,0) -- (30,2); \fill (30,2) circle (1.5pt);
\node[below=3pt,font=\footnotesize] at (0,0) {$0$};
\node[below=3pt,font=\footnotesize] at (5,0) {$5$};
\node[below=3pt,font=\footnotesize] at (11,0) {$11$};
\node[below=3pt,font=\footnotesize] at (20,0) {$20$};
\node[below=3pt,font=\footnotesize] at (25,0) {$25$};
\node[below=3pt,font=\footnotesize] at (30,0) {$30$};
\end{scope}
\end{tikzpicture}
\caption{Corollary~\ref{cor:gct} for $n=2$: the number of solutions of $4u+5v=t$, realized as $g(t\alpha,t\beta,t\gamma)$. The zeros are the positive numbers $20-4i-5j$ with $i,j\ge1$, which fill the cells below the diagonal; the last one is $ab-a-b=11$.}
\label{fig:hilbert}
\end{figure}

\subsection{One staircase suffices}
The arithmetic cycle used the freedom to prescribe capacities on individual colors. Suppose instead that the outer Schur label is fixed to be a full staircase. We can no longer choose those capacities independently, but a full staircase has a different useful property: in a two-dimensional color sector its consecutive parts differ by one, and in a one-dimensional sector the factor is a character. Thus a staircase can supply binary variables without any adjustable color margins.
\begin{theorem}[Realization by a staircase]\label{thm:stair}
Let $E\subset X\times Y\times Z$, where $X,Y,Z$ are pairwise disjoint finite sets of equal cardinality. There are polynomial-unary-size strict partitions $\alpha,\beta$ and a staircase $\rho_D=(D,D-1,\ldots,1)$ such that $g(\rho_D,\alpha,\beta)$ is the number of perfect three-dimensional matchings of $E$. More generally, if the fractional matching polytope
\[
 P_E=\{x\in\mathbb R_{\ge0}^{E}:\sum_{e\ni v}x_e=1\ (v\in X\cup Y\cup Z)\}
\]
is nonempty, then $\mathcal K_{\alpha,\beta,\rho_D}\cong\C[S_{P_E}]$.
Consequently positivity with one staircase argument and two strict arguments is $\mathsf{NP}$-hard, and exact computation is $\#\mathsf P$-hard under parsimonious reductions.
\end{theorem}
\begin{proof}
Put $n=|X|=|Y|=|Z|$ and $m=|E|$. The empty instance with $n=0$ gives one, realized by $((1),(1),(1))$; an isolated vertex gives zero, realized by $((3),(3),(2,1))$. Otherwise $m\ge n\ge1$. Use independent formal row weights $R_v$ for all vertices and $R_d$ for a dummy vertex, and a formal coordinate $\delta$. Introduce primary and complementary rows $R_v,R_v+\delta$ for every vertex, and $R_d,R_d-3\delta$ for the dummy. For $e=(i,j,k)\in E$ introduce independent coordinates $p_e,q_e,s_e$ and four columns
\[
 p_e,\quad q_e+R_k-R_j+2\delta,\quad q_e,\quad s_e.
\]
In them select respectively the row pairs for $i,j,k,d$. Denote the primary cell colors by $A,B,C,D_0$ and the complementary colors by $A',B',C',D_0'$. Thus $B=C+2\delta$, $A'=A+\delta$, $B'=B+\delta$, $C'=C+\delta$, $D_0'=D_0-3\delta$. We have $A+B=A'+C'$ and $D_0+C=D_0'+B'$. For each triple add two private $2\times2$ blocks of colors (Figure~\ref{fig:gadget})
\begin{equation}\label{eq:double}
 \begin{pmatrix}A&C'\\ A'&B\end{pmatrix},\qquad
 \begin{pmatrix}D_0&B'\\ D_0'&C\end{pmatrix}.
\end{equation}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,x=1.12cm,y=0.6cm]
\newcommand{\cellat}[4]{\filldraw[fill=#3,line width=0.5pt] (#2-1,-#1) rectangle (#2,-#1+1); \node at (#2-0.5,-#1+0.5) {#4};}
\begin{scope}
\draw[black!45,line width=0.5pt] (0,0) grid[xstep=1,ystep=1] (4,-8);
\draw[line width=0.8pt] (0,0) rectangle (4,-8);
\foreach \r/\c/\t in {1/1/$A$,3/2/$B$,5/3/$C$,7/4/$D_0$} {\cellat{\r}{\c}{black!18}{\t}}
\foreach \r/\c/\t in {2/1/$A'$,4/2/$B'$,6/3/$C'$,8/4/$D_0'$} {\cellat{\r}{\c}{white}{\t}}
\foreach \r/\t in {1/$i$,2/$i'$,3/$j$,4/$j'$,5/$k$,6/$k'$,7/$d$,8/$d'$} {\node[left] at (-0.03,-\r+0.5) {\t};}
\foreach \c/\t in {1/$p_e$,2/$\widetilde q_e$,3/$q_e$,4/$s_e$} {\node[above] at (\c-0.5,0.02) {\t};}
\end{scope}
\begin{scope}[xshift=6.6cm,yshift=-0.9cm]
\draw[line width=0.8pt] (0,0) rectangle (2,-2);
\cellat{1}{1}{white}{$A$}\cellat{1}{2}{black!18}{$C'$}\cellat{2}{1}{black!18}{$A'$}\cellat{2}{2}{white}{$B$}
\end{scope}
\begin{scope}[xshift=6.6cm,yshift=-2.7cm]
\draw[line width=0.8pt] (0,0) rectangle (2,-2);
\cellat{1}{1}{white}{$D_0$}\cellat{1}{2}{black!18}{$B'$}\cellat{2}{1}{black!18}{$D_0'$}\cellat{2}{2}{white}{$C$}
\end{scope}
\end{tikzpicture}
\caption{The cells used by one triple $e=(i,j,k)$ in Theorem~\ref{thm:stair}: four columns of the common block, with $\widetilde q_e=q_e+R_k-R_j+2\delta$, and the two private squares. Each color occurs once in the common block and once in a private square. Shaded cells carry $x_e$ and the other lettered cells carry $t-x_e$.}
\label{fig:gadget}
\end{figure}

Their diagonal sum identities allow additive row and column weights: take row weights $(0,\delta)$ and $(0,-3\delta)$ respectively, and the displayed first-row entries as column weights. Add an independent shift to the rows of each private block and subtract it from its columns.

Every selected color now occurs exactly twice, and all other colors occur once. Indeed in the common block all cells are distinct: columns with different private coordinates have differences involving a private coordinate; the only pair sharing one coordinate has difference $R_k-R_j+2\delta$, which is not a common row difference. Within each private square the four entries are distinct, and on the block diagonal the only coincidences with the common matrix are precisely the prescribed eight colors per triple, which are disjoint for different triples and between the two private squares. Off-diagonal blocks are distinguished by their independent shift differences. Within each such block a row difference cannot equal a nonzero column difference: private row differences are multiples of $\delta$, whereas common column differences are never such multiples; private column differences contain private column coordinates that do not occur in any row difference. The same argument gives distinct row and column weights. Specialize to integers as before.

There are $R=6n+2+4m$ rows and $C_0=8m$ columns. Prescribe residual margins $1$ on every column and each private row. On the common rows prescribe $1,\deg(v)-1$ on $v,v'$, and $n,m-n$ on $d,d'$. Every repeated color has residual margin one and each singleton margin zero. This is exactly the residual margin pattern of $\rho_{RC_0}$: in a two-dimensional sector the face factor is $(\det Y)^K\otimes Y$, where $K$ is the smaller of the consecutive staircase parts. In a singleton it is $(\det Y)^K$. Define $\alpha,\beta$ by adding these determinant shifts to the residual row and column margins, as in Lemma~\ref{lem:colored}. For any two successive rows the padding decreases by at least $C_0$, since the cell colors in each column strictly decrease and the smaller staircase part of each sector strictly decreases with the color order. Residual row margins differ by at most $m$. Hence $\alpha$ is strict; the same argument on columns gives strictness of $\beta$. The total residual mass on each side is $8m$, so the partition sizes agree.

We verify the maximal-weight identity even in infeasible instances. The private rows and columns, all of margin one, contribute half the sum of the eight selected colors per triple, by the two diagonal identities in \eqref{eq:double}. In the common block, the column contribution is the sum of its column weights. Its row contribution is the sum of primary row weights over the $3m$ incidences and $m$ dummy incidences, plus the correction $\delta(\sum_v(\deg(v)-1)-3(m-n))=0$. Hence the common block also contributes half the sum of the eight colors. This gives \eqref{eq:balance}, so the highest-weight vectors are precisely the monomials at the target.

At degree $t$ the two-dimensional sectors give $\Sym^tY$ after removing the determinant twists. Each private square has all four vertex margins $t$, so its diagonal exponents are a common value, with the off-diagonal exponents its complement to $t$. As a color is shared by exactly one common and one private cell, the common entries of colors $A,B$ are equal to $x_1$, while $A',C'$ equal $t-x_1$. Similarly $D_0,C$ equal $x_2$, while $D_0',B'$ equal $t-x_2$. The common column of $B,B'$ forces $x_1=x_2=x_e$. The primary vertex margins enforce $\sum_{e\ni v}x_e=t$. Complementary and dummy margins follow, since $\sum_e x_e=nt$. Conversely any such $x$ fixes every exponent. Their addition respects the Cartan product, giving the algebra statement and the count at $t=1$. The staircase size is $O((n+m)^4)$ and the output is explicit in polynomial time.

For the hardness assertions we reduce from circuits directly. Given a Boolean circuit with gates of bounded fan-in, take for every wire $w$ a variable $x_w$ and a complement $\bar x_w$ with $x_w+\bar x_w=1$. For every gate $g$ take a variable $y_{g,a}$ for each row $a$ of its truth table, listing input and output bits, with $\sum_a y_{g,a}=1$. For every pin $p$ of $g$ attached to wire $w$, impose $\bar x_w+\sum_{a:\,a_p=1}y_{g,a}=1$. Finally impose $x_{\rm out}=1$. Every equation is a sum of nonnegative variables equal to one. Each satisfying input has exactly one extension (the wire values, their complements and the gate rows are determined), and every solution restricts to a satisfying input. The occurrence-copy construction in the proof of Corollary~\ref{cor:stairstoric}, which uses only the combinatorics of such equations, turns this system into a tripartite hypergraph whose perfect matchings correspond bijectively to its solutions, with polynomial overhead. This is a parsimonious polynomial-time reduction from counting satisfying inputs of a circuit to counting perfect three-dimensional matchings, which gives both hardness assertions. A reduction of this kind is used in \cite{3DM}; we give it explicitly because the clause gadget in footnote~3 of arXiv:2207.05423v2 has, for the satisfying assignment $(x,y,z)=(1,0,1)$, the two extensions $(u_1,u_2,u_3,u_4)=(0,1,0,1)$ and $(1,0,1,0)$.
\end{proof}

\begin{corollary}[Toric geometry with one staircase]\label{cor:stairstoric}
Every normal projective toric variety occurs as $\operatorname{Proj}\mathcal K_{\alpha,\beta,\rho_D}$ with $\alpha,\beta$ strict.
\end{corollary}
\begin{proof}
It suffices to represent a rational polytope $P$ by a fractional perfect matching polytope, preserving the lattice after a Veronese regrading. As in Theorem~\ref{thm:poly}, write $P$ using nonnegative bounded variables and integral equations; introduce a complementary variable $M_0-x_i$ with equation $x_i+y_i=M_0$ for a common integral bound $M_0$, and replace each negative term by its positive complementary term minus its constant. All right-hand sides are then nonnegative by feasibility. Choose an integer $M>0$ at least as large as the right-hand sides and coordinate bounds. Divide the variables by $M$, introduce a variable $z$ with $Mz=1$, and pad each equation with copies of $z$ until its right-hand side is $1$. The resulting nonnegative system consists entirely of sums of occurrences equal to $1$ (repetitions are allowed), and every variable is at most $1$. At stretching degree $Mt$, its integral solutions are in additive bijection with $tP\cap\mathbb Z^d$, since $z=t$ and the rescaled variable exponents are precisely the original integral coordinates and uniquely determined auxiliaries.

To obtain a tripartite matching system, make three copies of every equation, one in each class. For a variable occurring $k$ times, replace its occurrences by $x_{j,c}$ ($1\le j\le k$, $c=1,2,3$). Add auxiliary variables $L_j,R_j$ and the following equations, with cyclic subscripts:
\[
\begin{array}{c|cc}
\text{class}&\multicolumn{2}{c}{\text{additional equations}}\\\hline
1&x_{j,2}+R_j=1&x_{j,3}+L_j=1\\
2&x_{j,1}+L_j=1&x_{j,3}+R_{j+1}=1\\
3&x_{j,1}+R_j=1&x_{j,2}+L_j=1.
\end{array}
\]
Every new variable occurs once in each class; the equations force the occurrence variables to agree and determine the auxiliary variables as complements. The three classes have equal numbers of equations, and the incidence triples of the variables are distinct. Regard equations as vertices and variables as edges of a tripartite hypergraph. Its matching polytope $P_E$ realizes the system, with all auxiliary coordinates additive after homogenization. Consequently the $M$th Veronese subalgebra of $\C[S_{P_E}]$, regraded by $t$, is $\C[S_P]$. Apply Theorem~\ref{thm:stair} and invariance of $\operatorname{Proj}$ under Veronese subalgebras. This argument asserts existence; the repeated coefficients and padding are not claimed to give polynomial binary overhead.
\end{proof}

The Veronese step is unnecessary for weighted polynomial rings: binary chains put their defining degree equation directly into the matching format. In general some regrading is needed by this method. The Ehrhart algebra of the interval $[0,2]$, namely $\C[X,Y,Z]/(XY-Z^2)$ with all generators in degree one, is not $\C[S_{P_E}]$ in its original grading for any $E$. Indeed the degree-one lattice points of $P_E$ are $0/1$ vectors, and three distinct $0/1$ vectors $p,q,r$ have six distinct pairwise sums $2p,2q,2r,p+q,p+r,q+r$: an equality $2p=q+r$ forces $p=q=r$ coordinatewise, and every other coincidence forces two of the points to agree. This would give at least six lattice points in degree two, whereas $\dim R_2=5$.

\begin{theorem}[Weighted polynomial rings with one staircase]\label{thm:stairweights}
Let $a_1,\ldots,a_k$ be positive integers, $k\ge1$, of total binary length $L$. There are explicitly constructible strict partitions $\alpha,\beta$ and a full staircase $\rho_D$ of common size $O(L^4)$ such that
\[
 \mathcal K_{\alpha,\beta,\rho_D}\cong\C[X_1,\ldots,X_k],\qquad \deg X_i=a_i,
\]
with the original grading. The construction takes polynomial time in $L$.
\end{theorem}
\begin{proof}
The monomial semigroup is given by $\sum_i a_i x_i=t$, $x_i\ge0$. Compute each $a_i x_i$ by a binary Horner chain starting at $x_i$ (the leading digit is one); each step is $p'=2p+\epsilon x_i$, $\epsilon\in\{0,1\}$. Replace it by the two sum equations
\[
 p'+\bar p'=t,\qquad p+p+\epsilon x_i+\bar p'=t.
\]
All intermediate values lie between $0$ and $a_i x_i\le t$, so complements are nonnegative and uniquely determined. The final sum equation and the chain equations have right-hand side $t$ and $O(L)$ total variable occurrences. The occurrence-copy construction of Corollary~\ref{cor:stairstoric} therefore applies directly at degree $t$, with no regrading. Its hypergraph has $O(L)$ vertices and edges and no isolated vertices or repeated edges. Its fractional matching polytope is nonempty, by taking $x_1=1/a_1$ and the other original variables zero at $t=1$. All auxiliary coordinates are uniquely determined and additive in $(t,x)$, giving the required graded semigroup isomorphism. Theorem~\ref{thm:stair} supplies the algebra realization and size bound.
\end{proof}

In particular, taking weights $2^n,2^n+1$ gives the series \eqref{eq:hilbert} even with one staircase label and two strict labels, of common size $O(n^4)$. Thus the same index obstructions hold with this additional shape restriction. Taking a single generator of degree $M$ shows that the first positive stretching degree can be any prescribed $M$, with staircase base labels of size polynomial in $\log(2M)$: the coefficient is $1$ exactly when $M\mid t$. Weighted polynomial rings also allow us to freeze all the base diagrams while varying the stretching degree alone.

\begin{corollary}[A counting table on a single stretching ray]\label{cor:singleray}
For every $f\in\#\mathsf P$ there are, for each input length $n\ge1$, strict partitions $\alpha_n,\beta_n$, a full staircase $\rho_{D_n}$, and an integer $T_n>0$, constructible in polynomial time in $n$ (the partitions in unary and $T_n$ in binary), such that
\[
 g(t\alpha_n,t\beta_n,t\rho_{D_n})=f(\operatorname{bin}_n(t-T_n))
 \qquad(T_n\le t<T_n+2^n).
\]
Here $\operatorname{bin}_n(x)$ is $(x_1,\ldots,x_n)$, where $x=\sum_{i=1}^n2^{i-1}x_i$. The stretching algebra can be chosen to be a weighted polynomial ring with eventually positive Hilbert function. By Theorems~\ref{thm:gradedcubic} and \ref{thm:gradedquad}, the same table occurs on rectangular cubic and quadratic plethysm stretching rays.
\end{corollary}
\begin{proof}
Use a polynomial-size bounded-fan-in (at most two-input) verifier circuit for $f$ with $n$ input bits and a fixed polynomial number of witness bits. Its Tseitin clauses (including the true output) uniquely determine the gate bits. Remove repeated literals and tautologies. A clause with literal sum $L_c$ is enforced by $L_c=1$ for width one, $L_c+(1-s_0)=2$ for width two, or $L_c+(1-s_0)+2(1-s_1)=4$ for width three. The slack bits are unique for each satisfying clause. An empty clause, if present, can instead be expressed by an inconsistent pair of unit clauses on a new bit. The resulting system on $k\ge n$ Boolean variables is $\sum_i c_{ji}^{\epsilon_i}=b_j$ ($1\le j\le q$), with $0\le c_{ji}^\epsilon\le2$ and $1\le b_j\le4$, and its solutions at a fixed input count precisely $f$.

Put $B=4k+5$, $Q=(k+1)2^n$, $r=k+q$. For each variable and choice $\epsilon\in\{0,1\}$ define a positive weight
\[
 w_i^\epsilon=Q\Big(B^r+B^{i-1}+\sum_{j=1}^q c_{ji}^\epsilon B^{k+j-1}\Big)+\ell_i^\epsilon,
\]
where $\ell_i^\epsilon=\epsilon 2^{i-1}$ for the input variables $1\le i\le n$ in least-significant-bit order and is zero otherwise. Set
\[
 T_n=Q\Big(kB^r+\sum_{i=0}^{k-1}B^i+\sum_{j=1}^q b_jB^{k+j-1}\Big).
\]
For $0\le x<2^n$, consider $\sum_{i,\epsilon}w_i^\epsilon z_i^\epsilon=T_n+x$ with nonnegative integral $z_i^\epsilon$. The target is less than $(k+1)QB^r$ (all lower digits are at most four), so at most $k$ weights can be selected with multiplicity. Their low-order contributions sum to less than $Q$, and every radix-$B$ digit sum is at most $2k<B$. Reduction modulo $Q$ and then digit comparison give the input $x$, the equations $z_i^0+z_i^1=1$, and the verifier equations. Conversely each accepting witness yields exactly one solution. Thus the weighted polynomial ring on these $2k$ generators has Hilbert function $f(\operatorname{bin}_n(x))$ at degree $T_n+x$. All weights have polynomial total binary length. Adjoining two consecutive weights $T_n+2^n,T_n+2^n+1$ leaves this interval unchanged and makes the degree support cofinite. Apply Theorem~\ref{thm:stairweights}.
\end{proof}
Choosing a fixed parsimoniously $\#\mathsf P$-complete function $f$ gives a uniform sequence of staircase rays for which evaluation at input $(1^n,t)$, with $t$ in binary, is $\#\mathsf P$-complete. Hardness uses the interval in the corollary; membership follows by guessing the exponents of a monomial of weighted degree $t$ in the explicit polynomial ring. Each exponent is at most $t$, and the weights are computable in polynomial time in $n$. This is a compressed ray evaluation problem, not a claim about unary expansion of the stretched labels or about a single permanently fixed triple. Figure~\ref{fig:singleray} carries out the construction for a small verifier.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,y=0.42cm]
\draw[line width=0.6pt] (0,0) -- (0.95,0);
\draw[line width=0.6pt] (0.92,-0.3) -- (1.06,0.3) (1.10,-0.3) -- (1.24,0.3);
\draw[line width=0.6pt] (1.21,0) -- (12.45,0);
\draw[line width=0.6pt] (12.42,-0.3) -- (12.56,0.3) (12.60,-0.3) -- (12.74,0.3);
\draw[-{Stealth[length=1.8mm]},line width=0.6pt] (12.71,0) -- (13.9,0) node[right]{$t$};
\draw[line width=0.6pt] (0,-0.2) -- (0,0.2); \node[below=3pt] at (0,0) {$0$};
\foreach \k/\v/\b in {0/1/000,1/2/100,2/2/010,3/4/110,4/0/001,5/0/101,6/1/011,7/2/111}{
  \pgfmathsetmacro{\x}{1.95+1.4*\k}
  \ifnum\v>0 \draw[line width=1pt] (\x,0) -- (\x,\v); \fill (\x,\v) circle (1.8pt); \else \draw[fill=white,line width=0.6pt] (\x,0) circle (1.8pt); \fi
  \node[above=2pt,font=\footnotesize] at (\x,\v) {$\v$};
  \node[below=3pt] at (\x,0) {$T{+}\k$};
  \node[below=15pt,font=\footnotesize] at (\x,0) {$\b$};}
\end{tikzpicture}
\caption{Corollary~\ref{cor:singleray} for $n=3$ and $f(x)=\#\{w\in\{0,1\}^2:(x_1\vee w_1)\wedge(\neg x_3\vee w_2)\wedge(x_2\vee\neg w_2)\}$. The values are $g(t\alpha_3,t\beta_3,t\rho_{D_3})$ at $t=T+x$, $T=103\,192\,213\,607\,128\,131\,696$, computed from the weighted polynomial ring of the proof by enumerating monomials. Below each degree is $x_1x_2x_3$, with $x=x_1+2x_2+4x_3$.}
\label{fig:singleray}
\end{figure}

For two identical staircase labels the corresponding positivity assertion is Saxl's conjecture, namely $g(\rho_k,\rho_k,\lambda)>0$ for every $\lambda\vdash |\rho_k|$; a proof appears in the preprint \cite{SaxlProof}. Theorem~\ref{thm:stair} gives hardness when only one staircase is prescribed, independently of Saxl's conjecture. It does not assert hardness of exact computation for a staircase tensor square.

\section{Further questions}\label{sec:conj}

Three questions remain: whether cubic plethysm realizes all plethysm coefficients, whether the graded construction extends to arbitrary reductive invariants, and which Young diagrams can be prescribed in advance.

Theorem~\ref{thm:main} shows that inner degree three suffices for all Kronecker multiplicities. By Proposition~\ref{prop:absorb}, arbitrary outer Schur labels can be absorbed into the inner representation; Proposition~\ref{prop:quad} already realizes quadratic plethysm in symmetric cubic plethysm. This suggests that inner degree three suffices for plethysm itself.

\begin{conjecture}[Cubic plethysm]\label{conj:cubic}
There is a polynomial-time map, in unary partition encoding, sending every Schur plethysm instance $(\lambda,\mu,\nu)$ to $(D,\rho)$ with $\rho\vdash 3D$ such that
\[
 a^\lambda_{\mu,\nu}=\ip{s_\rho}{h_D[h_3]}.
\]
\end{conjecture}
The conjecture would reduce the positive counting problems for both Kronecker coefficients and general Schur plethysm to the single family $h_D[h_3]$. Theorem~\ref{thm:stable} shows that, for fixed inner degree, there is already a uniform realization in stable plethysm and stable restriction with a rectangular label. The conjecture asks for a realization with the inner degree itself fixed at three.

Theorem~\ref{mix:thm:main} treats arbitrary sums of full mixed tensor products of standard and dual general linear representations. An arbitrary rational representation of a general linear group is a direct summand of such a module, but the invariant ring of the summand is in general a quotient of the invariant ring of the larger representation. This does not provide an isomorphism of the required type. Likewise, embedding a reductive group in a general linear group does not identify its invariants with the general linear invariants of a full mixed tensor module. These are two reasons to distinguish the following question from the mixed tensor theorem.

\begin{conjecture}[Reductive invariant algebras]\label{conj:univ}
Let $H$ be a connected complex reductive algebraic group acting rationally on a finite-dimensional space $W$, and let a commuting algebraic torus action give a lattice grading $R=\C[W]^H=\bigoplus_{\xi\in\Gamma}R_\xi$. Assume $R_0=\C$, each $R_\xi$ is finite-dimensional, and an integral linear functional on $\Gamma$ is strictly positive on every nonzero degree in the support of $R$. Put $\sigma=\operatorname{cone}\{\xi:R_\xi\ne0\}$ and $L=\Gamma\cap\operatorname{span}_{\mathbb R}(\sigma)$. Then there exist finite-dimensional $A,B,C$ and an injective integral linear map $F$ on $L$ taking $\sigma\cap L$ to triples of partitions of equal size, of lengths bounded by $\dim A,\dim B,\dim C$, respectively, such that
\[
 R\cong\bigoplus_{\xi\in\sigma\cap L}\mathcal B(A,B,C)_{F(\xi)}
\]
as $L$-graded algebras, with the original multiplication on each side.
\end{conjecture}
The conjecture would extend both plethysm realizations to arbitrary rational reductive invariants. It is also natural to ask whether the two fixed Kronecker shapes can both be rectangles, or equal.

The staircase construction of Theorem~\ref{thm:stair} uses consecutive unequal parts to provide independent two-dimensional sectors. Corollary~\ref{cor:stairstoric} shows that even a staircase label suffices for arbitrary projective toric geometry. A partition $\rho$ is a sum $\sum_{i\geq1}(\rho_i-\rho_{i+1})(1^i)$ of fundamental weights. We conjecture that the number of nonzero summands, rather than their coefficients or positions, controls its universal realization capacity.

\begin{conjecture}[Prescribed Young diagrams]\label{conj:shape}
Let $H$ be a connected complex reductive algebraic group and $W$ a finite-dimensional rational $H$-module. Let $R=\C[W]^H=\bigoplus_{t\geq0}R_t$ have a nonnegative integral grading induced by a commuting algebraic $\C^\times$-action on $W$, with $R_0=\C$ and finite-dimensional graded components. There is an integer $c(R)\geq1$ such that, for every partition $\rho$ having at least $c(R)$ distinct positive parts, there are partitions $\alpha,\beta\vdash|\rho|$ with
\[
 R\cong\mathcal K_{\alpha,\beta,\rho}
\]
as graded algebras.

Moreover, there is a universal polynomial $P$ such that, for every $\lambda,\mu,\nu\vdash m\geq1$ and every $\rho$ with at least $P(m)$ distinct positive parts, one can construct, in time polynomial in $|\rho|$, partitions $\alpha,\beta\vdash|\rho|$ satisfying
\[
 \mathcal K_{\lambda,\mu,\nu}\cong\mathcal K_{\alpha,\beta,\rho}
\]
as graded algebras.
\end{conjecture}
The prescribed diagram is unchanged, and the isomorphisms preserve the original grading, without localization, degeneration, dilation or passage to a Veronese subalgebra. The second assertion would make a single staircase of polynomial size universal for all Kronecker stretching algebras of a given input size. The first would give every sufficiently corner-rich diagram the same realization capacity for any fixed invariant problem of a connected reductive group. By Theorem~\ref{thm:gradedcubic}, each such algebra would also occur in rectangular cubic plethysm.

\section*{AI statement}
These results grew out of ideas I studied while working on Kostka--Foulkes polynomials and their generalization to arbitrary root systems through Lusztig's $q$-analogues of weight multiplicities. I returned to some of these ideas while investigating asymptotic bounds for Kronecker and plethysm coefficients.

The mathematical arguments were developed primarily with GPT-6.2 at high reasoning effort, over many turns of conversation. AI assistance was also used in reviewing and reorganizing the manuscript. My role consisted primarily of supplying earlier work and ideas, formulating questions, directing the investigations, and seeking stronger and more general results. I understand parts of the arguments, and several directions that I do not yet sufficiently understand have been left as conjectures.

I am sharing these results in the hope that the mathematical connections and methods will stimulate further research.

\end{document}